\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,array,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hmargin=1.15in,vmargin=1.11in]{geometry}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\normalfont\small\authors}{}{\PackageError{author}{The author block could not be set}{}}
\makeatother
\usepackage[hidelinks,bookmarksnumbered,linktocpage=true]{hyperref}
\hypersetup{pdftitle={Integral cellular bases and wall filtrations for finite Coxeter groups},
  pdfauthor={Yifeng Zhang},
  pdfsubject={Integral cell data and simultaneous adapted bases for finite Hecke algebras},
  pdfkeywords={Iwahori-Hecke algebras, unequal parameters, cellular bases, Kazhdan-Lusztig cells, asymptotic algebras, elementary divisors}}
\allowdisplaybreaks[2]
\newcommand{\roomfor}[1]{\par
 \ifdim\pagetotal<\pagegoal
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip\relax
    \newpage
  \fi
 \fi}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathcal H}
\newcommand{\cc}{\mathfrak c}
\newcommand{\dd}{\mathfrak d}
\newcommand{\LL}{\mathscr L}
\newcommand{\RR}{\mathscr R}
\newcommand{\ba}{\mathbf a}
\newcommand{\La}{\Lambda}
\newcommand{\la}{\lambda}
\newcommand{\vphi}{\varphi}
\newcommand{\spc}{\operatorname{sp}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\ol}{\overline}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexa}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\newcommand{\Zwa}{\Z_W}
\title[Integral cellular bases and wall filtrations]{Integral cellular bases and wall filtrations\\ for finite Coxeter groups}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}

\date{}
\subjclass[2020]{Primary 20C08, Secondary 16G99, 20F55, 05E10}
\keywords{Iwahori--Hecke algebras, unequal parameters, cellular bases,
Kazhdan--Lusztig cells, asymptotic algebras, elementary divisors}
\begin{document}

\begin{abstract}
The Kazhdan--Lusztig cells of a finite Coxeter group can merge
when a weight reaches a parameter wall.
The characters of the merging cells do not determine the integral
lattices or the products on the resulting sections.
Using the positive type $B$ cell-ring and incidence theorems, we
construct constant cellular bases for any prescribed incident
chamber, over the integers in Weyl type, and show that over a
domain containing the defining coefficient ring one basis serves
all saturated constant two-sided ideals exactly when every leading
Schur coefficient is a unit.
For the matching families in types $B$ and $D$ we determine all
elementary divisors for separation of the simple blocks and, at a
positive integral type $B$ wall, compare the two Gram determinants.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
\enlargethispage{2pt}

At equal positive weights the dihedral group of order eight has
a two-sided Kazhdan--Lusztig cell of size six. On either side
of equality the same six elements occur in cells of sizes
$1,4,1$. These are the ranks of three tensor squares. To recover
three integral layers inside the six-dimensional module one must
specify the sublattices and the products on their quotients.
Even after this has been done, the three rational projections
need not preserve the integral lattice.

The basis of Kazhdan and Lusztig \cite{KL} and its unequal-parameter
version \cite{LusztigCells,LusztigBook} give the cells by left
and right multiplication. A weight assigns a value to each
conjugacy class of simple reflections. A finite list of linear
equalities in these values divides the parameter space into open
chambers and their faces. Bonnaf\'e's semicontinuity conjectures
\cite{BonSemi} ask for such an arrangement, for a description of
the partition on each face, and for integral filtrations of the
corresponding cell modules. In type $B$ the asymptotic case and
the domino description were developed in
\cite{BI,BGIL,GIP,PietrahoRelation}. Tang's preprints
\cite{TangP,TangDomino} address Lusztig's properties and the
domino partitions. We use the positive type $B$ theorem of
\cite{TangP} and the type $B$ incidence theorem of \cite{ZS}
as inputs. Their role is specified in Section~\ref{sec:pre}.

A cellular basis in the sense of Graham and Lehrer \cite{GL}
specifies the action on each column and a bilinear form controlling
multiplication. In type $B$ there are the bitableau constructions
of \cite{DJM,DJMathas} and the domino bases proposed by Bonnaf\'e and
Jacon \cite{BJ}. Geck \cite{Gcell,Glead} obtained cell data from
leading coefficients over rings in which certain primes are
invertible. His isomorphism theorem \cite{Giso} relates these
coefficients to the asymptotic algebra. For type $D_n$,
Hu, Mathas and Rostam \cite[Corollary~5.14]{HMR} prove graded
cellularity over fields of characteristic different from two,
without requiring a square root of the Hecke parameter.
Hudak and Lai \cite[Theorem~A and \S6.1]{HudakLai} give cell
data for the Hu algebra and apply them to the equal-size
bipartition part in type $D_{2m}$ under separation assumptions.
Our datum in type $D_n$ is ungraded. It is defined over
$\Z[\Gamma]$, has constant coefficients in the cell coordinates,
and specializes in characteristic two as well. We work throughout
with the normalized generators specified in Section~\ref{sec:pre}.
The integral problem involves the lattice in each simple block and the congruences
between distinct blocks. In the exceptional groups the description
of the asymptotic algebra by equivariant bundles
\cite{LO} makes these congruences accessible through characters
of finite stabilizers. In type $H_4$ we use the diagonal rings
of Alvis \cite{AlvisRing}. Three mixed products suffice to
recover the lattices needed for the largest two-sided cell.
For the cell of size $488$ in an unequal-parameter chamber of
type $F_4$, exactly twelve of the $120$ orders of the five labels
give integral cellular chains. Separating all five blocks at once
requires both $2$ and $3$ to be units.

The immediate predecessor of the present construction is
\cite[Theorems~5.2, 5.5, 5.7 and Corollary~6.13]{ZS}.
It gives the type $B$ wall sections and a finite transfer theorem
using irreducible fine columns and an augmented character equality.
Those restrictions matter in type $F_4$, where a chamber column
can have three constituents. Here we prove that extracting
coefficients of multiplication recovers literal coordinate
projections. These projections act before augmentation and
preserve every ideal defined by constant combinations of the
basis vectors. The resulting filtrations retain the multiplication
and the involution of a two-sided section. The integral forms
are relevant to the comparisons in \cite{ZBJ,ZCrit}.
For the related questions of order, connectivity under
bidirectional edges and restriction of $W$-graphs, see
\cite{ZOrder,ZDomino,MZ,ZRows}.

Write $\Z[\Gamma]$ for the group ring of the ordered group of
weights and $\HH_X$ for the Hecke algebra of weight $X$. For
finite $W$ put $\Zwa=\Z[2\cos(2\pi/m_{st}):s,t\in S]$, where
$m_{st}$ is the order of $st$. This is $\Z$ for Weyl groups.
We use the involution given by inversion on the standard basis.
A basis is called constant if the transition from the
Kazhdan--Lusztig basis $c_w=C_w^\dagger$, where
$T_s^\dagger=-T_s^{-1}$, has entries in the ground ring,
independent of the monomials of $\Gamma$.
A constant ideal is obtained by extending a submodule of this
constant lattice. It is saturated if the quotient lattice is
torsion-free. A basis is adapted to an ideal when a subset of
the basis spans it. A filtration refines the wall cells if it
first orders their lower ideals and then inserts steps inside
each successive quotient. To specialize from a chamber to a
face we perturb the wall weight infinitesimally in a direction
inside the chamber, then set the infinitesimal monomials to one.
In $B_n$ write $b$ for the short-end weight and $a$ for
the others.

We call a left cell, or its module, a column. A simple label is an irreducible
character in characteristic zero. Write $f_\la$ for the reciprocal
of its coefficient in the trace of the asymptotic algebra
\eqref{eq:schur}. In types $B$ and $D$ a matching pairs certain
entries of a two-row symbol that occur just once. A corner consists
of the coordinates in the intersection of one column with the
inverse of a second column.
To separate its simple blocks we intersect the integral lattice with
each rational block and sum the intersections.

For the assertions covering all finite types we use
\cite[Theorem~4.1]{TangP} for Lusztig's properties in positive
type $B$ and \cite[Theorem~4.9 and \S5]{ZS} for the partitions
and the chamber comparison there. The projection and transfer
arguments use the cell-ring properties of
Proposition~\ref{prop:P} and the specified partition refinements.
In particular, the auxiliary type $B$ algebra used for $D_n$
has one end of weight zero and needs only the equal-parameter
theory of $D_n$.

\begin{theorem}[Main results]\label{th:main}
Let $W$ be finite, with the inputs of Section~\ref{sec:pre}.
\begin{enumerate}
\item At each weight $X$, choose any incident chamber and its
infinitesimal lift at $X$.
Each two-sided cell at $X$ admits a filtration with the
specialized chamber sections, including their products and
involutions. The corresponding column filtration has the
specialized chamber columns as sections, grouped by two-sided
cell. Bonnaf\'e's Conjecture~B holds. The two-sided filtration
refines to a constant cellular basis of $\HH_X$ over
$\Zwa[\Gamma]$ supported on the cells at $X$. This basis
specializes over any commutative coefficient algebra.
\item Let $R$ be a domain containing $\Zwa$. A basis of the
constant $R$-lattice adapted to every saturated constant two-sided
ideal exists if and only if all $f_\la$ at $X$ are units of $R$.
When it exists, the basis can be chosen cellular.
\item In a nonzero matching corner in types $B$ and $D$, let $l$
be the number of cycles in the union of the two matchings,
after the reduction in type $D$ of Section~\ref{sec:match}.
The quotient by the sum of the block intersections is
\[
       \bigoplus_{k=1}^l(\Z/2^k\Z)^{\binom lk}.
\]
At $b=ra$ with $a>0$ and $r$ a positive integer, the least
common denominator of the isotypic projections on a type $B$
column with $2d+r$ single entries is $2^d$. For $d>0$ the two incident
flags at such a wall have the incidence pairing~\eqref{eq:inc}, with Gram
determinant ratio~\eqref{eq:det}.
\end{enumerate}
\end{theorem}

Section~\ref{sec:pre} fixes the conventions and the external
inputs. Sections~\ref{sec:operators}--\ref{sec:flags} construct
the projections and transfer and give the simultaneous basis
criterion. Sections~\ref{sec:corners}--\ref{sec:finite} treat
one-dimensional multiplicity spaces, matchings and dihedral
groups. Sections~\ref{sec:equiv} and~\ref{sec:S5} construct
the exceptional integral orders. Section~\ref{sec:assembly}
assembles the finite cell data, including the coefficient rings
for the noncrystallographic groups. Section~\ref{sec:defect}
computes denominators and elementary divisors.

\section*{Declaration of AI use}
\begingroup\small
\interlinepenalty=10000
During the preparation of this work, OpenAI ChatGPT and Codex were used to assist with literature searches, proof drafting and revision, the development of computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.
\par\endgroup

\section{Preliminary}\label{sec:pre}

\subsection{Parameters, cells and conventions}
Except where explicitly extended, $(W,S)$ is a finite Coxeter system.
Write $\ell$ for length, $\le$ for Bruhat order and $\overline S$ for
the set of conjugacy classes of simple reflections. A weight $X$ takes
values in a totally ordered abelian group $\Gamma$. It is additive
on length-additive products and is specified by a function on
$\overline S$. Write $A=R[\Gamma]=\bigoplus_{\gamma\in\Gamma}R v^\gamma$
for a commutative coefficient ring $R$ with identity. The Hecke
algebra $\HH_X$ has the braid relations and
\[
  (T_s-v^{X(s)})(T_s+v^{-X(s)})=0 .
\]
The standard basis $T_w$ is obtained from reduced words. The bar
involution inverts the monomials and sends $T_w$ to $T_{w^{-1}}^{-1}$.
Augmentation sends all monomials to one and gives $R[W]$.

We take the Kazhdan--Lusztig elements first over $\Z[\Gamma]$.
The bar-fixed $C_w$ lies in
$T_w+\sum_{y<w}\Z[\Gamma_{<0}]T_y$. We use
\[
      c_w=C_w^\dagger,\qquad T_s^\dagger=-T_s^{-1},\qquad
      T_w^*=T_{w^{-1}},
\]
where $\dagger$ is a linear automorphism and $*$ a linear
anti-involution. They commute and $c_w^*=c_{w^{-1}}$.
This is the convention of \cite[Theorem~2.5 and \S2]{Giso},
using a lower-case letter for the dagger basis. For the construction
and the other standard convention see \cite{KL,LusztigBook}.
We use the integral structure constants
\[
         c_xc_y=\sum_z h_{x,y,z}c_z,\qquad \ol h_{x,y,z}=h_{x,y,z}.
\]
All preorders and leading coefficients refer to these integral
polynomials before any scalar reduction.

The left preorder is generated by $z\le_L y$ if $c_z$ occurs in
$c_s c_y$ for a simple $s$. Use right multiplication for $\le_R$
and both for $\le_{LR}$. Their equivalence classes are respectively
the left, right and two-sided cells. Inversion exchanges the first two.
In each preorder a lower set contains with each element all its
predecessors. Its coordinate span is an ideal on the appropriate side.
For a cell $D$ write $V_D$ for the span of the weak lower set of $D$
modulo the span of its strict lower set. Its basis is indexed by $D$.
In the two-sided case this quotient retains both the external
bimodule actions and an internal multiplication. See
\cite[\S8]{LusztigBook}. We call a constituent of a left cell the
isomorphism class of a simple summand after augmentation in
characteristic zero.

\subsection{Weak specialization and the arrangement}
Let $\psi\colon\widetilde\Gamma\to\Gamma$ be a weakly order-preserving
homomorphism, meaning that nonnegative elements have nonnegative
images. If $X=\psi Y$, the coefficient map
$v^\gamma\mapsto v^{\psi(\gamma)}$ identifies the base change of
$\HH_Y$ with $\HH_X$ on the standard basis. We denote this scalar
extension by $\spc$. A choice used below is
$Y=(X,\delta)$ in the lexicographic order, with first coordinate
dominant. Projection to $X$ amounts to setting the infinitesimal
variables equal to one.

\begin{lemma}[Constant transition {\cite[Lemma~5.1]{ZS}}]\label{lem:trans}
In the identification just described,
$\spc(c_w^Y)=c_w^X+\sum_{y<w}n_{yw}c_y^X$ with $n_{yw}\in\Z$.
\end{lemma}
\begin{proof}
In the $T$-basis all coefficients in the lower terms of
$\spc(C_w^Y)$ have nonpositive exponents. Triangular inversion
of the $X$ basis keeps this property. The two bases are bar
invariant, hence so are the transition coefficients. A bar-fixed
polynomial supported at nonpositive exponents is an integer.
Applying $\dagger$ to both bases leaves the matrix unchanged.
This argument of \cite[Lemma~5.1]{ZS} works for infinite $W$ as
well, since the lower Bruhat interval of $w$ is finite. The
positive wall case also occurs in
\cite[proof of Lemma~4.10]{TangP}.
\end{proof}

A finite arrangement here is a list of integral linear forms on
weights, understood up to nonzero rational multiples. A facet is
given by the signs of all forms, a chamber by strict signs.
Incidence allows strict signs to become zero. We use the same
language for ordered groups, as in \cite[\S3]{BonSemi}.
When Conjecture~A below holds, the hyperplanes of its unique
minimal arrangement are called essential hyperplanes
\cite[Proposition~3.11 and \S3.D]{BonSemi}. For
irreducible groups with two classes use $a,b$ for the two values,
with $b$ the short endpoint weight in type $B_n$. In one class
write $a$ for the common value.

\begin{table}[ht]
\centering
\caption{Hyperplanes for the finite cell partitions. For products
take the union of the pullbacks from the factors.}\label{tab:walls}
\begin{tabular}{@{}lll@{}}
\toprule
Factor & Hyperplanes & Partition input\\
\midrule
One class & $a=0$ & \cite[\S\S2--3]{BonSemi}\\
$B_n$, $n\ge2$ & $ab=0$, $b=\pm ja$, $1\le j<n$ &
 \cite[Theorem~4.9]{ZS}\\
$F_4$ & $ab=0$, $b=\pm a,\ \pm 2a$, $a=\pm 2b$ &
 \cite[Theorem~5.4]{BonSemi}\\
$I_2(2m)$ & $ab=0$, $b=\pm a$ &
 \cite[Proposition~5.1]{BonSemi}\\
\bottomrule
\end{tabular}
\end{table}

In Table~\ref{tab:walls}, $ab=0$ abbreviates the two coordinate
hyperplanes. Bonnaf\'e's Conjecture~A asserts constancy of the three
partitions on facets and describes the partition on a face as the
join of those of all incident chambers and the translations from
the zero-weight parabolic on the appropriate sides. The table uses
precisely this partition statement. Conjecture~B asks, for any one
incident chamber and a cell on the face, for a filtration of the
augmented integral cell module, with successive quotients direct
sums of the chamber cell modules contained in it. Comparable chamber
cells must occur in weakly increasing preorder. The character version
is denoted by $\mathrm B^-$ \cite[\S4]{BonSemi}.

\begin{lemma}[Finite sign control]\label{lem:signs}
For finite $W$ there is a finite rational subdivision on which the
augmented bases, preorders and all degree comparisons used for the
leading products are fixed. A weight can be replaced by an integral
weight with the same finite data. One can require preservation of
any further finite list of signs.
\end{lemma}
\begin{proof}
For a fixed finite list this is the sign-preserving specialization
of \cite[Lemma~2.2]{ZS}, also used in \cite{TangP}. To see uniform
finiteness, perform the triangular bar construction in increasing
Bruhat order. At each step the finite supports consist of integral
linear forms in the simple weights. Branch according to comparisons
of their values, including equalities, before collecting terms and
taking negative parts. There are finitely many steps, with finitely
many branches at each. Do the same for products, degrees and all
coefficient identities in one or two independent groups of variables.
The union of the comparison lists works. On any branch one can
choose an integral point by the fixed-list assertion. The subdivision
can be finer than Table~\ref{tab:walls}.
\end{proof}

Changing the signs of any collection of weight classes is effected
by $T'_s\mapsto\epsilon_s T_s$ where $\epsilon_s=-1$ on the changed
classes and $1$ elsewhere. This takes $c'_w$ to $\epsilon_w c_w$
for the corresponding linear character $\epsilon$ and commutes
with $*$. This sign transport preserves the partitions, with the
corresponding twist on augmented characters
\cite[\S2]{BonSemi}.

\subsection{Leading coefficients and zero weights}\label{sub:asym}
Define $\ba(z)=\max_{x,y}\deg h_{x,y,z}$, with degree the largest
exponent of a nonzero polynomial. The maximum exists and is
nonnegative since $h_{1,z,z}=1$. Put
$\gamma_{x,y,z^{-1}}=[v^{\ba(z)}]h_{x,y,z}$.
The integral asymptotic algebra has basis $t_w$ and product
\[
                t_x t_y=\sum_z\gamma_{x,y,z^{-1}}t_z .
\]
For clarity we group the precise consequences of Lusztig's
properties that will be used \cite[\S\S14,18,20--21]{LusztigBook}.

\begin{proposition}[Cell-ring input]\label{prop:P}
For finite $W$ the following assertions hold with the inputs
specified below.
\begin{enumerate}
\item The function $\ba$ is constant on a two-sided cell. It strictly
increases when one moves to a strictly smaller two-sided cell.
Within a two-sided cell different left cells are incomparable for
$\le_L$, and similarly on the right. Two-sided cells are stable
under inversion.
\item A nonzero leading coefficient in $t_x t_y$ at $t_z$ requires
$x,y,z$ to be in a common two-sided cell, with
$y\sim_L z$, $x\sim_R z$ and $x\sim_L y^{-1}$. The product is
associative, $t_w^*=t_{w^{-1}}$, and
$J=\bigoplus_\cc J_\cc$ is a sum of unital rings on the
two-sided cells.
\item For each left cell $D$ there is a self-adjoint idempotent
$e_D$ equal to a signed basis vector. Right multiplication by $e_D$
selects the coordinates in $D$, and left multiplication selects
$D^{-1}$. These idempotents sum to $1_J$. The symmetrizing trace
$\tau$ satisfies $\tau(t_x t_y^*)=\delta_{xy}$.
\item On the quotient $V_\cc$ the left and right Hecke actions
commute even with independent sets of parameters for the two
copies of the given weight.
\end{enumerate}
\end{proposition}
\begin{proof}
At positive weights these are P4, P8--P11, P14, P15 and the
standard cell-ring consequences of P1--P15. In (3) one uses
$e_D=n_d t_d$ for the unique distinguished involution $d$ of $D$,
with $n_d=\pm1$ from P5. The assertion follows from P2, P3, P5,
P7 and P13. See \cite[\S18]{LusztigBook} and
\cite[\S2]{Giso}. In (4), an intermediate index between two
indices in one cell stays in that cell. P15 is thus the commutation
identity on the quotient. This is the independent-variable form
used in \cite[\S2]{TangP}.

For equal positive parameters use \cite[\S15]{LusztigBook} and
\cite[Theorem~5.3(a)]{Giso}. In that case we also use nonnegativity
of the structure constants \cite{EW,duCloux}. For positive dihedral
and $F_4$ weights use \cite[Propositions~5.1--5.2]{Giso}.
For arbitrary positive integral weights in type $B_n$ we invoke
Tang's preprint \cite[Theorem~4.1]{TangP}. Lemma~\ref{lem:signs}
extends the finite lists of identities to ordered groups. Products
of factors have tensor product bases, additive degrees and product
preorders. Negative values are handled by sign transport.

We spell out the zero-weight case. Write $I=\{s:X(s)=0\}$,
$G=W_I$, and let $\widetilde W$ have as simple reflections the
$G$-conjugates of $S\setminus I$. After sign transport the induced
weight is positive. By \cite{BonDyer} and
\cite[Proposition~2.10 and Corollaries~2.12--2.13]{BonSemi},
\[
 W=\widetilde W\rtimes G,\qquad
 c_{xg}=\widetilde c_x u_g,\qquad
 u_g=(-1)^{\ell(g)}T_g .
\]
Indeed the dagger sends each zero-weight simple generator to
its negative. The group $G$ acts on $\widetilde W$ by diagram
automorphisms, and
\begin{equation}\label{eq:cross}
 c_{xg}c_{yh}
    =\sum_z \widetilde h_{x,\,g y g^{-1},\,z}\,c_{zgh}.
\end{equation}
The left cells are $G\widetilde D$ for the left cells
$\widetilde D$ of $\widetilde W$, the right cells are their
inverses, and the two-sided cells are $G\widetilde\cc G$.
Comparisons descend to comparisons of translates. Thus (1)
follows from the positive case. Formula~\eqref{eq:cross} gives
$\ba(xg)=\widetilde{\ba}(x)$ and $J=\widetilde J\rtimes G$.
The usual crossed-product notation here uses a formal group unit
for $g$, with $t_{xg}$ represented by $\widetilde t_x[g]$.
It gives (2) and (3) with $e_{G\widetilde D}=\widetilde e_{\widetilde D}$
and trace zero on all nonidentity group components.

For (4), on an input $\widetilde c_y u_h$ the two actions of
$\widetilde c_x u_g$ on the left and $\widetilde c_z u_k$ on the
right compare on the positive cell containing $gyg^{-1}$. The
left multiplier there is $\widetilde c_x$ and the right multiplier
is $\widetilde c_{ghz(gh)^{-1}}$. After discarding lower terms
the two orders agree by the positive identity, with common group
component $ghk$. This also covers the trivial subgroup
$\widetilde W=1$.
\end{proof}

\subsection{Simple labels and trace normalization}\label{sub:trace}
Let $\Zwa=\Z[2\cos(2\pi/m_{st}):s,t\in S]$ where $m_{st}$ is the
order of $st$, and $F=\Frac(\Zwa)\subset\R$. This is a splitting
field for $W$, and $\Zwa=\Z$ for Weyl groups
\cite[Theorem~6.3.8]{GP}. For an empty generating set take $\Zwa=\Z$.
Use $d_\la$ for the dimension of a simple labelled by $\la$.

\begin{lemma}\label{lem:generic}
Over $F$ the algebra $J$ is split semisimple. Its simple labels can
be identified with $\Irr(W)$ by augmentation of Lusztig's map.
The multiplicity of $\la$ in the augmented left cell $D$ is the
rank of $e_D$ on its $J$-simple. The generic Hecke algebra over
$\Frac(F[\Gamma])$ has the same blocks and labels.
\end{lemma}
\begin{proof}
We recall the argument of \cite[Theorem~2.9 and
Remark~2.11]{Giso} in a form also covering~\eqref{eq:cross}.
On each quotient the left action commutes with right multiplication
by $J_\cc$, by taking leading coefficients in part (4) of
Proposition~\ref{prop:P}. Its value on $1_{J_\cc}$ defines an
algebra map to the extended cell ring. Together these give a map
$\vphi$ from the Hecke algebra to the extended $J$. Its kernel
after any specialization acts by zero on every cell section of a
linear extension of the two-sided order. A product of as many kernel
elements as there are cells therefore kills the regular module.
At augmentation in characteristic zero the group algebra is
semisimple, so this nilpotent ideal is zero. Equal dimensions give
an isomorphism, and its determinant gives an isomorphism over the
generic field as well. The left-cell column is $J e_D$ at
augmentation, which proves the multiplicity assertion. This is
\cite[Lemma~21.2 and Proposition~21.4]{LusztigBook} in the positive
case.
\end{proof}

Write the Schur expansion of the based trace as
\begin{equation}\label{eq:schur}
             \tau=\sum_\la f_\la^{-1}\tr_{V_\la}.
\end{equation}
Each simple $V_\la$ belongs to exactly one cell ring. For a
nonnegative weight the coefficient $f_\la$ is the leading coefficient
at the \emph{lowest} exponent of the usual Hecke Schur element for
$T_1\mapsto1$, $T_{w\ne1}\mapsto0$. This is
\cite[Proposition~20.6 and Corollary~20.7]{LusztigBook}.
For use on an axis, the same proof works with~\eqref{eq:cross}.
If $\la$ belongs to $\cc$ and $d=\ba(\cc)$, the coefficient of
$v^{-d}$ in $\vphi_\cc(c_x)$ is $t_x$ for $x\in\cc$ and zero
otherwise, by the identity of $J_\cc$ and bar symmetry. In the
expansion of $(-1)^{\ell(x)}T_x$ in the $c$-basis all proper lower
terms have strictly positive exponents, by triangular inversion.
Hence the coefficient of $v^{-d}$ in its character is
$\tr_{V_\la}(t_x)$, interpreted as zero outside $\cc$.
Applying the character orthogonality formula to the dual Hecke bases
$T_x,T_{x^{-1}}$ and to $t_x,t_{x^{-1}}$ gives~\eqref{eq:schur}
with the claimed normalization.

\subsection{Cell data and their forms}\label{sub:datum}
We use Graham and Lehrer's definition \cite{GL}. A cell datum for
a finite free algebra over a commutative ring consists of a finite
poset of labels, finite nonempty index sets and a basis
$b^\la_{ij}$ on the ordered pairs of each index set, with
\[
 (b^\la_{ij})^*=b^\la_{ji},\qquad
 h b^\la_{ij}\equiv\sum_k r_h(k,i)b^\la_{kj}
                   \pmod{\text{smaller labels}},
\]
where the coefficients are independent of $j$. We take smaller
labels first. The module $\Delta_\la$ with these matrices is the
cell module. For a linear extension, the section at $\la$ is
$\Delta_\la\otimes\Delta_\la$ with flip and product
\begin{equation}\label{eq:GL}
 (u\otimes v)(x\otimes y)=\beta_\la(v,x)u\otimes y .
\end{equation}
The symmetric form $\beta_\la$ is the cell form. The second factor
has the right action through $*$. On passing to a split semisimple
field the sections are the individual matrix blocks. These facts
are \cite[\S\S1--3]{GL}. We use the term \emph{cellular filtration}
for a chain with such sections and lifts satisfying the basis
axioms. This convention specifies the anti-involution and allows
forms that become degenerate after a change of coefficients.

Geck's construction \cite[Theorem~3.1]{Gcell} and
\cite[Theorem~5.5]{Glead} uses leading matrix coefficients over
a ring containing $\Zwa$ with all $f_\la$ invertible. In the
positive case it gives constant combinations supported on the
corresponding two-sided cells under P1--P15. The specialization
statement \cite[Corollary~5.6]{Glead} uses the good ring for a
universal weight. In type $B$ we also use the signed chamber
datum of \cite[Lemma~5.6]{ZS}, with the two-sided order. Its
specialized tensor sections are \cite[Theorem~5.7]{ZS}. Dagger
transport takes the statement to the convention above if necessary.

We recall three comparisons. First, the construction from a finite
tabular algebra with suitable cell data on the coefficient rings
is due to Green and Martin \cite[Theorem~2.2.1]{GreenMartin}.
Our test in Theorem~\ref{th:criterion} concerns the same prescribed
basis on the two sides of a leading-coefficient operation.
Second, over a field the radical of a cell form is the submodule
of vectors pairing to zero with every vector. For the nonzero
forms the quotients by these radicals are absolutely simple and
exhaust the simple modules without repetition. Their multiplicities
in the cell modules form a triangular matrix, with diagonal entries
one on the surviving labels \cite[\S3, especially 3.4 and 3.6]{GL}.
The stronger ordering by the $\ba$-value of the generic label
(the common value on its cell for nonnegative parameters) occurs
in the good-characteristic basic-set theorem
\cite[Theorem~2.1]{Jacon}. We use the latter only for comparison.

Third, a bimodule isomorphism of split simple tensor sections
respecting the flip is a scalar times the tensor square of an
intertwiner. This is the rigidity used in
\cite[Lemma~3.1 and Corollary~3.6]{ZBJ}. The opposite filtrations
in type $B$ are compared after inverting two in \cite[\S3]{ZCrit}.
We prove the integral comparisons below, including the assertion
about the scalar over a principal ideal domain.

\subsection{Classical symbols}\label{sub:symbols}
A partition $\la\vdash n$ of
$n$ is a weakly decreasing list of positive row lengths of sum $n$.
Its diagram is left justified, with rows numbered from the top.
Write $\la'_j$ for column heights and $m_j=m_j(\la)$ for the
number of parts of size $j$. Dominance $\mu\unlhd\la$ means
$\sum_{i\le h}\mu_i\le\sum_{i\le h}\la_i$ for each $h$,
appending zeros. A removable box is the last box in the last
row of some length $j$. Write $\la\downarrow j$ for the resulting partition. A bipartition
of $n$ is an ordered pair of partitions of total size $n$.
The empty partition has size zero.

For $B_n$ the adjacent transpositions have weight $a$ and the sign
generator has weight $b$. Suppose $a>0$ and $b=ra$ with
$r\in\Z_{\ge0}$. The irreducibles are indexed by bipartitions
$(\lambda,\mu)$ of $n$. The degree is the number of standard
bitableaux, filled increasingly in rows and columns in each
component with the numbers $1,\ldots,n$ used once in total
\cite{DJM,DJMathas}. In units of $a$ a symbol has two rows
\[
 \{\lambda_i+N+r-i:1\le i\le N+r\},\qquad
 \{\mu_j+N-j:1\le j\le N\},
\]
where $N$ is large enough and missing parts are zero.
Increasing $N$ adds one to the entries and adjoins a zero in each
row. A single is an entry in just one row, a double an entry in
both. Reordering the singles between the rows, keeping the row
lengths, gives a symbol family. Write $2d+r$ for their number.

For $r>0$ the following are the symbol and character results of
\cite[Propositions~22.14, 22.24 and \S23]{LusztigBook} and
\cite[Proposition~6.3]{Gconstruct}, with \cite{Gerr} and the
positive-parameter input in Proposition~\ref{prop:P}.
One has $f_\la=2^d$. The left-cell characters are the constructible
characters. Their supports are obtained by placing $d$ noncrossing
pairs and $r$ free vertices on the ordered singles, with no pair
enclosing a free vertex. Keep precisely the choices putting opposite
ends of each pair in different rows and the free vertices in the
longer row. Each constituent occurs once, and every such pattern
occurs. The equivalence with admissible involutions follows by
successive removal of adjacent pairs. For $r=1$ this gives the
equal-parameter rule. Off the integral walls the open positive
chambers have $f_\la=1$, by the same formula with nonzero remainder
or by the asymptotic formula when $b>(n-1)a$.

For $D_n$, $n\ge4$, take the two equal-length rows at $r=0$,
modulo interchange. The labels with identical rows split into two
irreducibles. In all other cases there are $2m$ singles, $m>0$,
and the left-cell rule uses noncrossing perfect matchings, modulo
simultaneous row interchange. Each resulting constituent occurs
once. A split label occurs alone. These are
\cite[\S22.26]{LusztigBook} and
\cite[Proposition~6.7]{Gconstruct}. We use only the character
description in this argument.

\begin{lemma}\label{lem:Df}
At $b=0$ the type $B$ coefficient for $2m$ singles is $2^m$.
The type $D$ coefficient for $2m>0$ singles is $2^{m-1}$, and
the two split coefficients are one.
\end{lemma}
\begin{proof}
To include $b=0$ directly, use the symbol formula of Geck, Iancu
and Malle \cite{GIM}, in the form of \cite[Theorem~2.9]{CJ}
with parameters $q=v^{2a}$ and $Q_0=1,Q_1=-1$. These are the
parameters obtained by scaling the adjacent generators by $v^a$
and keeping the involution at the short endpoint. The numerator
has leading absolute coefficient $2^N$ from $(Q_0-Q_1)^N$.
In the denominator a pair of equal beta numbers in the two rows
contributes $2$, and every other factor has leading absolute
coefficient one. The number of doubles is $N-m$. Hence the
coefficient is $2^m$ by Section~\ref{sub:trace}.

At $b=0$ the subgroup in~\eqref{eq:cross} is $D_n$ and the based
trace restricts to its based trace \cite[Lemma~6.6]{Gconstruct}.
The action map at augmentation restricts as well, as follows from
the same crossed product. An unordered nonsplit label has the two
ordered lifts, and an equal-row label restricts to the two split
labels, each once \cite[\S22.26]{LusztigBook}. Comparing the
reciprocal coefficients in~\eqref{eq:schur} proves the assertion.
\end{proof}

\subsection{Two formulas for bipartitions}\label{sub:JM}
Here are the precise conventions for two standard formulas we will
combine. Let $s_1,\ldots,s_{n-1}$ be the adjacent transpositions
and let $t$ change the first sign. Work with $a>0$, $b=ra$,
$r\ge0$ integral. Set $q=v^{2a}$, $U_0=v^bT_t$,
$U_i=v^aT_{s_i}$ for $i\ge1$. Then the quadratic roots are
$q^r,-1$ for $U_0$ and $q,-1$ for the other $U_i$. Put
\[
 L_m=q^{1-m}U_{m-1}\cdots U_1 U_0 U_1\cdots U_{m-1},
 \qquad Z_n=\sum_{m=1}^n L_m .
\]
In particular $L_1=U_0$. These are the Jucys--Murphy elements
of the Ariki--Koike algebra. The sum is central. On the generic
simple labelled by $(\lambda,\mu)$ its scalar is
\begin{equation}\label{eq:JM}
 \sum_{(i,j)\in\lambda} q^{r+j-i}-
 \sum_{(i,j)\in\mu}q^{j-i}.
\end{equation}
Here $(i,j)$ denotes a box in row $i$ and column $j$.
This is the residue formula of
\cite[(2.1), Corollaries~3.15, 3.17]{MathasUnits} and
\cite[Example~2.16 and Proposition~3.4]{MathasSeminormal}.
The two cyclotomic parameters have opposite signs and so are
separated over the generic characteristic-zero field, including
at $r=0$. The first component has the trivial sign-change
character at augmentation, in agreement with
\cite[\S\S22.4, 22.10--11]{LusztigBook}.

Perturb the second weight to $ra+\epsilon$, where
$0<\epsilon<a$ is infinitesimal. In the first row of the
symbol replace each entry $x$ by $ax+\epsilon$, and in the
second replace it by $ax$. By
\cite[Proposition~22.14(b)]{LusztigBook} the $\ba$-value is
the sum of the minima over all unordered pairs of distinct
positions, less the same sum for the empty bipartition with the
same row lengths. The formula holds for an infinitesimal by
Lemma~\ref{lem:signs}, or by comparing the linear forms at
integer weights with $a$ sufficiently large and $\epsilon=1$.

\subsection{Positive data in type \texorpdfstring{$F_4$}{F4}}\label{sub:inputf}
We use the notation of Geck \cite[Tables~1--2]{Giso}.
For $0<a<b$, $b\ne2a$, the only nonsingleton family has labels
$4_1,6_1,6_2,12_1,16_1$, with coefficients $2,3,3,6,2$.
By \cite[\S22.27]{LusztigBook} and \cite[\S7.4]{Gconstruct},
its three left characters are
\[
       4_1+16_1,\qquad 6_1+12_1+16_1,\qquad
       6_2+12_1+16_1 .
\]
Here and below repetitions of columns are allowed. The other
families have coefficient one. At $b=2a$ this five-label family
persists, and two further families have degrees $1,2,8,9$ each.
All these assertions concern ordinary labels, using augmentation
of the dagger convention.

\subsection{Dihedral input}\label{sub:dihedralinput}
For $I_2(2m)$ and weights $b>a>0$ on $s,t$, respectively, use
\cite[\S\S7--8]{LusztigBook} and the explicit rules in
\cite[proof of Proposition~5.1]{Giso}. Let $s_k,t_k$ be
alternating words of length $k$ starting as indicated. In increasing
two-sided order the four singleton cells at the ends are
$\{s_{2m}\},\{s_{2m-1}\}$, then the middle cell, then
$\{t\},\{1\}$. For $1\le k<2m$,
\[
 c_t c_{s_k}=c_{t_{k+1}},\qquad
 c_s c_{t_k}=c_{s_{k+1}}+
  [k>1](v^{b-a}+v^{a-b})c_{s_{k-1}}+[k>3]c_{s_{k-3}},
\]
where a false indicator omits its term. A left descent gives the
scalar $v^{X(s)}+v^{-X(s)}$ for a generator $s$.
For $I_2(2m+1)$ the middle cell consists of all elements except
the identity and longest element. Xu's
\cite[Theorem~1.2 and Proposition~4.2]{Xu} identifies its based
ring with two by two matrices over the odd part of the Verlinde
ring. In the notation $S_{-1}=0,S_0=1,S_{j+1}=xS_j-S_{j-1}$
the latter full ring is $\Z[x]/(S_{2m})$, and its odd part has
basis $S_0,S_2,\ldots,S_{2m-2}$, with trivial involution.
This presentation follows from multiplication by the second basis
element in \cite[Definition~4.1]{Xu}.

\subsection{The finite equivariant model}\label{sub:LO}
For a finite group $G$ and a finite $G$-set $\Omega$, an equivariant
bundle on $\Omega\times\Omega$ consists of complex vector spaces
$D_{xy}$ with compatible isomorphisms $D_{xy}\to D_{gx,gy}$.
Its Grothendieck group $K_G(\Omega\times\Omega)$ has a basis of
simple bundles, one for each orbit of pairs and irreducible
representation of a representative stabilizer. The ring product
and duality are
\[
 (D*_{\rm conv}E)_{xz}=\bigoplus_y D_{xy}\otimes E_{yz},
       \qquad (D^*)_{xy}=(D_{yx})^\vee .
\]
We use the following special cases of Losev and Ostrik's realization
of Lusztig's cell rings
\cite[\S\S6.2, 6.7--6.8, Example~6.17, Theorem~7.4 and
Remark~7.7]{LO}. For a nonexceptional equal-parameter cell of a
Weyl group the based ring is this convolution ring for Lusztig's
quotient $G$ and the union of orbits attached to the left cells.
The equivalence is used on Grothendieck rings. Although the based
algebras in \cite[\S6.2]{LO} are written over $\Q$, the identification
matches the individual basis elements. It therefore identifies
their integral spans. Duality agrees with inversion, as can also
be read from the coefficient of the unit summands in a product.

\begin{table}[ht]
\centering\small
\caption{Equivariant input for the nonexceptional cells of
$E_6,E_7,E_8$. The notation $S_\nu$ means a Young subgroup.}
\label{tab:LO}
\begin{tabular}{@{}lll@{}}
\toprule
$G$ & Possible stabilizers & Types needed\\
\midrule
$1$ & $1$ & all three\\
$S_2$ & $S_2,1$ & all three\\
$S_3$ & $S_3,S_2,1$ & all three\\
$S_5$ & $S_\nu$ for $\nu\vdash5$, $\nu\ne1^5$, and $D_8$ & $E_8$\\
\bottomrule
\end{tabular}
\end{table}

In Table~\ref{tab:LO}, $D_8$ is the order-eight stabilizer of a
matching on four letters with the fifth fixed. The $S_5$ case is
the orbit $E_8(a_7)$. The three exceptional cells in types
$E_7,E_8$ have based ring a matrix ring over the group ring of
order two. The associator of the pointed category does not alter
the based product or duality
\cite[\S6.7 and the exceptional case of \S7]{LO}.
For the equal-parameter classical types we will use the character
input above. The matching descriptions and the interpretation of
the number of circles in \cite[\S\S6.5--6.6 and Lemma~6.16]{LO}
are also relevant to the integral lattices in Section~\ref{sec:match}.

\subsection{Young permutation endomorphisms}\label{sub:Young}
A partition $\nu$ of $n$ specifies a Young subgroup
$S_\nu=\prod_j S_{\nu_j}\subset S_n$ and the Young orbit
$S_n/S_\nu$ of ordered blocks of these sizes. Use $M^\nu$ for its
integral permutation module and $[\nu]$ for the rational simple.
We often omit commas in small partitions. Dominance compares all
initial partial sums of parts. Young's rule for the multiplicity
of $[\nu]$ in $M^i$ counts semistandard tableaux of shape $\nu$
and content $i$, weak along rows and strict down columns. In
particular $\nu$ must dominate $i$ and the diagonal multiplicity is
one. We use also the ordinary branching rule and the exterior power
description of hook representations \cite{JK,Sagan}.

For the endomorphism order of a direct sum of Young permutation
modules we use Green's codeterminant basis \cite{Green},
equivalently \cite[\S3 and Corollary~13, $q=1$]{CS}.
A matrix from one orbit to another is an equivariant integral
kernel precisely when constant on the pair orbits. An orbit
indicator is specified by the matrix of intersection cardinalities
of the two ordered block decompositions. For a semistandard
tableau $S$ of shape $\nu$ and content $i$ let
$F_S\colon M^\nu\to M^i$ be the orbit indicator whose intersection
numbers record the counts of each entry in each row.
The products $F_S F_T^{\rm tr}$ form an integral basis as the
shapes and tableaux vary, with transpose exchanging the indices.
This is the ordinary product of the two orbit matrices in the
codeterminant. The result restricts to any chosen list of orbits
by keeping the appropriate contents. Equivalently, the basis
theorem over every field gives integrality since these are integer
matrices in the orbit basis.

We record its lattice consequence. Take dominant shapes first.
For comparable shapes, larger ones occur earlier. Each product
factors through $M^\nu$, so has rational support only on labels
dominating $\nu$. Counting by Young's rule identifies each
initial span with the intersection of that rational ideal with
the whole integral order. In the $\nu$ section the products are
outer products of the restrictions of $F_S,F_T$ on the unique
copy of $[\nu]$ in $M^\nu$. In particular the multiplicity lattice
in the $i$ argument is spanned by the restrictions of \emph{all}
equivariant integral maps $M^\nu\to M^i$. Indeed in this corner,
the terms of earlier shape have zero restriction to $[\nu]$ and the
diagonal tableau of content $\nu$ gives the identity.
This proves the precise normalization of the tensor lattices used
below.

\subsection{The icosahedral types}\label{sub:H}
For $H_3,H_4$ write $\varpi=(1+\sqrt5)/2$ and
$\mathcal R=\Z[\varpi]=\Zwa$. The cell and column lists used here
are \cite{Alvis,AlvisRing}, \cite[Proposition~5.5 and Table~3]{Mar}
and \cite[Example~5.1]{RT}. Excluding the $H_4$ cell of size
$9144$, every two-sided cell has columns of a single character,
either simple or the sum of two distinct simples. In the latter
case every diagonal corner has basis $1,x$ with
$x^*=x$ and $x^2=1+\epsilon x$, where $\epsilon=0$ or $1$.
In $H_3$ the two possibilities occur at $\ba=3$ and at
$\ba=1,6$, respectively. In $H_4$ they occur at $\ba=3,18$
and at $\ba=1,2,22,31$, respectively. For the distinction between a based ring and the
categorical data of its realizations see \cite{RT,TangFourier}.

For the large cell of $H_4$ use $a,b,c,d$ in a path with bond
orders $3,3,5$. Its $\ba$-value is $6$. Its $24$ columns have
sizes $326,392,436$ in groups of $8,10,6$, with the characters of
\cite[Table~3]{Mar}. We call their types $A,B,C$ and take as
representatives $A_1,A_9,A_{19}$ in the notation of \cite{Alvis}.
Use the diagonal corner bases
$a_1,\ldots,a_{14}$, $b_1,\ldots,b_{18}$, $c_1,\ldots,c_{24}$
in exactly the orders of Tables~1, 3, 5 of \cite{AlvisRing}.
Here a lower-case letter with a numerical subscript refers locally
to a $t$-basis vector. The units are $a_1,b_1,c_2$.
We use the diagonal multiplication tables of
\cite[\S\S4--6]{AlvisRing}. Its matrices have the input in the row.
The matrix of left multiplication on column vectors is their
transpose.

We also use a right string reversal. Write a word as a shortest
parabolic coset representative followed by an alternating suffix
in $s,t$ of length $k$, where $m$ is the order of $st$.
For $0<k<m$ keep the first letter of the suffix and replace
its length by $m-k$. Fix the other words. At equal parameters
this defines a map on left cells which intertwines their Hecke
actions by the indicated permutation of their bases
\cite[Theorem~6.2 and Corollary~6.5]{BGtau}.
The right descent set $\{s:\ell(ws)<\ell(w)\}$ is constant on a
left cell \cite[\S2]{KL}. We use unequal descent sets after string
operations only to distinguish cells. No converse for these
rank-two tests is required, cf.~\cite[Theorem~1.1]{ZVogan}.

\section{Coordinate projections on the wall}\label{sec:operators}

Fix $X$ and put $A=R[\Gamma]$. Write
\[
 M=M_R=\bigoplus_{w\in W}R c_w,\qquad
 M[E]=\bigoplus_{w\in E}R c_w,\qquad
 p_E\colon M\longrightarrow M[E]
\]
for the constant lattice, a coordinate submodule and the corresponding
coordinate projection. Here and below we also use $p_E$ for its composite
with the inclusion, and for its $A$-linear extension. In particular,
$\HH_X=A\otimes_R M$. The two multiplications on $M[\cc]$ that will
occur are the leading multiplication of $J_\cc$ and the multiplication
of the Hecke cell quotient after extension to $A$.

\begin{definition}\label{def:constant}
An $R$-submodule $U$ of $M$ is a \emph{constant left ideal} if
$A\otimes_R U$ is a left ideal in $\HH_X$. Define constant right and
two-sided ideals in the same way. For $x\in W$ and $g\in\Gamma$ let
\[
 L_{x,g}(m)=[v^g](c_xm),\qquad R_{x,g}(m)=[v^g](mc_x)
 \quad (m\in M),
\]
where coefficients are taken in the $c$-basis. Denote the unital
$R$-algebras of endomorphisms generated by the two sets of operators by
$\LL$ and $\RR$, respectively.
\end{definition}

A constant left ideal is exactly an $\LL$-submodule of $M$, since
$A\otimes_R U=\bigoplus_{g\in\Gamma}v^g U$. The analogous condition
on the right uses $\RR$. One can use just the simple generators on
either side. Indeed $c_s$ is a unit multiple of $T_s$ plus a scalar
and the coefficients of a product are finite convolutions.
The definition refers to the original lattice and the original
parameter group. It does not assert that every Hecke ideal has such a
description.

\begin{theorem}[Coordinate projections]\label{th:proj}
Let $R$ be any commutative ring with identity. For a two-sided cell
$\cc$ one has $p_\cc\in\LL\cap\RR$. If $D$ is a left cell, then
$p_{D^{-1}}\in\LL$ and $p_D\in\RR$. More generally, each operator
of left multiplication by $t_x$ on $J_\cc$, extended by zero outside
$M[\cc]$, belongs to $\LL$ for $x\in\cc$. The right analogue holds
in $\RR$.
\end{theorem}

\begin{proof}
Write $M[d]$ for the coordinates of value $\ba=d$ and $p_d$ for
their projection. If $u=\sum_{\ba(x)=d}u_xt_x$, put
$L_{u,d}=\sum_x u_xL_{x,d}$. The degree bound on the output and
the support of the leading coefficients give
\begin{equation}\label{eq:projection}
 \im L_{u,d}\subseteq\bigoplus_{b\ge d} M[b],
 \qquad p_d L_{u,d}(m)=u\,p_d(m).
\end{equation}
The product on the right is in $J[d]=\bigoplus_{\ba(\cc)=d}J_\cc$,
with $c_y$ identified with $t_y$. In particular an input of smaller
value contributes nothing at value $d$, even if it contributes at a
higher value.

Start with the largest value of $\ba$ and proceed downwards. Once
$p_b$ is known to belong to $\LL$ for $b>d$, the operator
\[
 \left(1-\sum_{b>d}p_b\right)L_{u,d}
\]
belongs to $\LL$ and is precisely left multiplication by $u$ on
$J[d]$, zero elsewhere. Take successively the identity of $J[d]$,
the identity of $J_\cc$, and the left-cell idempotent $e_D$.
The corresponding projections are $p_d,p_\cc,p_{D^{-1}}$.
Conjugation by $*$ gives the assertions on the right.
\end{proof}

The side of the last projection matters. A left ideal is preserved by
cuts into \emph{right} cells. To cut a two-sided ideal into columns
one uses the coefficient operators on the right. The claim concerns
operators on the lattice, and it makes no claim that the projections
are multiplications by idempotents of $\HH_X$.

\begin{corollary}\label{cor:cuts}
Every constant two-sided ideal admits the two decompositions
\[
 U=\bigoplus_\cc U_\cc
   =\bigoplus_{\substack{D,E\ {\rm left\ cells}}}
          \bigl(U\cap M[D\cap E^{-1}]\bigr),
 \qquad U_\cc=U\cap M[\cc]=p_\cc U.
\]
Under $M[\cc]=R\otimes J_\cc$, $U_\cc$ is an ordinary two-sided
ideal of the cell ring. Both statements pass to pairs $U\subset V$
by taking coordinate quotients. For a constant left ideal one has
the first decomposition and the further cuts by right cells, with
$U_\cc$ a left ideal of the cell ring.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{th:proj}. The coordinate projections on $M$
commute, and their restrictions to any one of the displayed partitions
sum to the identity.
\end{proof}

\begin{example}[A projection before specialization]\label{ex:a1}
For $W=\langle s\rangle$ of order two and $X(s)=a>0$ one has
$c_s^2=(v^a+v^{-a})c_s$. In the order $(c_1,c_s)$ the two
coefficients $L_{s,a},L_{s,0}$ are $E_{22},E_{21}$, where $E_{ij}$
is a matrix unit. Thus a constant two-sided ideal is
$\mathfrak a c_1\oplus\mathfrak b c_s$ with
$\mathfrak a\subseteq\mathfrak b$ ideals of $R$.
At $a=0$ the wall basis uses $c_s=-T_s$, whereas the old $c_s$
specializes to $1-T_s$. In the wall basis $c_s^2=1$. There is a single two-sided cell.
For example, $\Z(1+c_s)$ is then an ideal. This explains why the
parameter group is fixed in Definition~\ref{def:constant}.
\end{example}

\subsection{The multiplication left on a cell}
Write $V_\cc$ for the Hecke cell quotient and identify its underlying
module with $A\otimes J_\cc$. In the following formulas juxtaposition
on that module denotes the extended product of $J_\cc$. Denote the
quotient product by $\star$ and the two external actions by a dot.
Put $e=e_\cc$, the identity of $J_\cc$.

\begin{proposition}[The cell product]\label{prop:sandwich}
For $h\in\HH_X$ and $x,y\in A\otimes J_\cc$ one has
\begin{align}
 h\cdot x&=(h\cdot e)x,& x\cdot h&=x(e\cdot h),\label{eq:ext}\\
 x\star y&=x\Phi_\cc y,&
 \Phi_\cc&=e\star e=\Phi_\cc^* .\label{eq:sandwich}
\end{align}
The highest term of $\Phi_\cc$ is $v^{\ba(\cc)}e$. In particular
$\Phi_\cc$ becomes a unit over $\Frac(A)$ if $R$ is a domain.
\end{proposition}
\begin{proof}
On the quotient, the two external actions with independent variables
commute by P15. Taking the top coefficient in the right variable gives
commutation of the left action with ordinary right multiplication by
$J_\cc$. Evaluating at $e$ proves the first equality
in~\eqref{eq:ext}. The other follows in the same way. Applying these
relations to representatives of $x$ and $y$ gives
$x\star y=(x\star e)y=x(e\star e)y$. Inversion fixes $e$ and
interchanges the two factors. Taking the coefficient of $v^{\ba(\cc)}$
in $e\star e$ gives $e^2=e$. Left and right multiplication by $\Phi_\cc$
therefore both have determinants with leading coefficient $1$.
\end{proof}

Formula~\eqref{eq:ext} is Lusztig's action on a cell, in the
normalization of \cite[Theorem~2.9 and Remark~2.10]{Giso}.
The use of independent variables here is the one in
\cite[\S\S2--3]{TangP}. It is useful that the same coordinates
also give the projections on the \emph{whole} lattice.

\begin{corollary}[Gluing constant ideals]\label{cor:glue}
Choose an ordinary two-sided ideal $U_\cc$ in each $R\otimes J_\cc$.
Their direct sum is a constant two-sided ideal if and only if, for
$\dd<_{LR}\cc$ and $s\in S$, all the coefficients of
\[
 p_\dd(c_s U_\cc),\qquad p_\dd(U_\cc c_s)
\]
belong to $U_\dd$. The condition on the left alone classifies
constant left ideals formed from left ideals of the cell rings.
\end{corollary}
\begin{proof}
The terms staying in $\cc$ preserve the indicated ideal by
\eqref{eq:ext}. All other terms go to strictly smaller cells.
Necessity follows from the coordinate projections, and sufficiency
from generation by the $c_s$.
\end{proof}

\begin{remark}\label{rem:finiteproj}
The proof of Theorem~\ref{th:proj} uses only the degree bound,
leading support, cell units and finiteness of the set of larger
values needed in the induction. With infinitely many cells the same
argument works on a fixed vector if these values form a finite set
and the leading units act locally as finite sums. In this case the
conclusion is preservation of submodules, since the finite expression
for a projection can depend on the vector.
\end{remark}

\begin{lemma}[Constant intertwiners]\label{lem:inter}
Let $e_i,e_j$ be two column idempotents in the same cell. On the
corresponding constant column lattices, the maps commuting with
all left coefficient operators are precisely the right multiplications
by elements of $e_i(R\otimes J_\cc)e_j$, from column $i$ to
column $j$. In their $t$-bases, transposition takes such a map
to right multiplication by the image under $*$.
\end{lemma}
\begin{proof}
Commuting with the coefficients implies commuting with left
multiplication by every $t_x$ in the cell, by taking the top
coefficient. The value on $e_i$ therefore determines the map and
lies in the stated corner. Conversely every such right multiplication
commutes with the external action by~\eqref{eq:ext}, hence with
its coefficients. The last assertion follows from the pairing
$\tau(xy^*)$.
\end{proof}

\section{Integral transfer to a face}\label{sec:transfer}

Let $Y$ specialize weakly to $X$ as in Section~\ref{sec:pre}.
The point of the argument below is to remove the character
assumptions in \cite[Theorem~5.2]{ZS}. The projection method for
spectral thresholds in \cite[Lemma~4.10]{TangP} is a precursor.
Use $A=R[\Gamma]$ at $X$ and write $b_w=\spc(c_w^Y)$ in $\HH_X$.
The transition in Lemma~\ref{lem:trans} puts every $b_w$ in $M$.
Keep the preorders of $Y$ on these indices. Write
$B_I=\bigoplus_{w\in I}R b_w$ for $I\subseteq W$.
If $I$ is a two-sided lower set for $Y$, $B_I$ is a constant
two-sided ideal. The specialized lower ideal and its successive
quotients are computed on these bases since their original inclusions
split over the coefficient ring.

\begin{lemma}[Projected bases]\label{lem:pivot}
Let $I$ be a two-sided lower set for $Y$. Let $E$ be a union of
intersections of left and right cells at $X$. Then
\begin{equation}\label{eq:pivot}
 B_I\cap M[E]=p_E B_I
       =\bigoplus_{w\in I\cap E}R\, p_E b_w.
\end{equation}
For $I'\subseteq I$ another such lower set, the images indexed by
$(I\setminus I')\cap E$ are a basis of the corresponding quotient.
These formulas commute with arbitrary extension of the constant
ring. They hold for a left lower set and a union of right cells as well.
\end{lemma}
\begin{proof}
Projection to the $c$-coordinates in $I$ gives an isomorphism
$B_I\to M[I]$ by Bruhat unitriangularity. By
Theorem~\ref{th:proj}, $p_E$ acts on $B_I$. It commutes with
projection to $I$. The resulting image identifies with $M[I\cap E]$,
where the indicated vectors have a unitriangular matrix. The same
argument works for $I'$ and the bases are nested.
\end{proof}

For a two-sided cell $\cc$ at $X$ and a left cell $D$ at $X$ use
$V_\cc,V_D$ for their Hecke quotients. We view their elements in the
corresponding coordinates. For a two-sided lower set $I$ at $Y$ put
\begin{equation}\label{eq:filtration}
 F_I(E)=A\otimes_R p_E B_I\ \subseteq\ V_E,\qquad E=\cc\text{ or }D.
\end{equation}
These are subbimodules for $\cc$ and left submodules for $D$.
Indeed, take representatives supported on $E$, multiply, and project
back. For $D$ this multiplication is on the left. Stability of $B_I$
and Theorem~\ref{th:proj} give the claim. In the two-sided case
these are also $*$-stable ideals of $V_\cc$.

\begin{theorem}[Integral transfer]\label{th:transfer}
Assume the left, right and two-sided partitions of $Y$ refine those
of $X$. Take any linear extension of the two-sided order of $Y$,
smaller cells first. In the filtration \eqref{eq:filtration} take
successive initial segments $I'\subset I$ differing by a two-sided
cell $\dd$. Writing $\spc V$ for scalar extension of a $Y$-module,
one has the following assertions.
\begin{enumerate}
\item For $\dd\subseteq\cc$, projection to $\cc$ induces an isomorphism
\begin{equation}\label{eq:algtransfer}
 \spc V_\dd^Y \ \simeq\ F_I(\cc)/F_{I'}(\cc)
\end{equation}
of $\HH_X$-bimodules, preserving multiplication and $*$. The
section is zero for every other two-sided cell.
\item For every left cell $D$ at $X$, projection to $D$ induces an
isomorphism of left $\HH_X$-modules
\begin{equation}\label{eq:lefttransfer}
 \bigoplus_{\substack{D'\ {\rm left\ cell\ at}\ Y\\
                        D'\subseteq\dd\cap D}}
                  \spc V_{D'}^Y
       \ \simeq\ F_I(D)/F_{I'}(D).
\end{equation}
Inversion gives the right-module assertion.
\item All the submodules in a given filtration and the displayed
isomorphisms have the bases of Lemma~\ref{lem:pivot}. The conclusions
survive arbitrary base change out of $A$.
\end{enumerate}
\end{theorem}

\begin{proof}
First take the quotient $A\otimes_R(B_I/B_{I'})$ in the full
algebra. It is $\spc V_\dd^Y$. For $w\in\dd$ the class of $b_w$ is
represented by $p_\cc b_w$ since on every other cell the difference of
the two projected ideals is zero by Lemma~\ref{lem:pivot}.
The inclusion of $p_\cc B_I$ induces a bijection on the two quotients.
Multiplication of two representatives supported in $\cc$, or the
external action on either side of one such representative, can be
projected back to $\cc$ without changing the class. Inversion preserves
$\cc$. This proves~\eqref{eq:algtransfer}.

On this quotient there are now two decompositions as a left module.
The $Y$-columns are direct summands since different left cells in
$\dd$ are incomparable for $\le_L^Y$. This remains true after
specialization. The $X$-columns are also direct summands, by
\eqref{eq:algtransfer}, the projected bases, and incomparability of
different left cells in $\cc$. On the sum of the $Y$-columns contained
in $D$ use the $X$-column projection $p_D$. It is left linear and takes
the basis indexed by $\dd\cap D$ to the basis with the same indices
in~\eqref{eq:pivot}. This proves~\eqref{eq:lefttransfer}, including
the case of an empty intersection. All sequences in question are
split as sequences of free modules over the coefficient ring, with
explicit complements. This proves the base change assertion.
\end{proof}

Only two-sided refinement is needed for~\eqref{eq:algtransfer}.
In~\eqref{eq:lefttransfer} there is no irreducibility requirement on
$V_{D'}^Y$. In particular the argument neither compares ranks using
ordinary characters nor assumes a character identity at the wall.
Since the decomposition on the left of~\eqref{eq:lefttransfer} is
a direct sum, its summands can also be inserted one at a time.
This is the step which permits reducible chamber cells.

\begin{corollary}[Nested faces]\label{cor:tower}
For weak specializations $Y\to X\to Z$ with two-sided refinement,
the two-sided isomorphisms are transitive on a fixed $Y$-section.
More precisely, projecting first at $X$ and then at $Z$ gives the
same map on that section as projecting directly at $Z$.
\end{corollary}
\begin{proof}
At the first step the difference from the original representative
lies in $A\otimes B_{I'}$. Specialize it and project to the final
cell. It then belongs to the previous step of the final filtration.
The parameter maps themselves compose on the standard basis.
\end{proof}

\subsection{The finite arrangements}
For a finite irreducible factor the arrangement in
Table~\ref{tab:walls} is the one for the cell partitions. In
particular, if $Y\to X$ is weak, each of its signed linear forms
retains its sign or becomes zero. Hence the facet of $X$ is incident
to that of $Y$. In two variables a nonzero proper face is a ray,
and its only proper specialization within the arrangement is the
origin. Thus the chamber refinement in Conjecture~A gives refinement
for every such pair. At the origin the unique cell of each kind is
the entire factor. For products these assertions hold factor by factor.

\begin{corollary}\label{cor:finiteb}
With the finite-type inputs of Section~\ref{sec:pre}, the filtrations
of Theorem~\ref{th:transfer} apply to every weak specialization of
weights of a finite Coxeter group. In particular Bonnaf\'e's
Conjecture~B holds for finite Coxeter groups, including $F_4$.
\end{corollary}
\begin{proof}
The first assertion follows from the preceding discussion. For
Conjecture~B one must compare a wall $X$ with an \emph{arbitrary}
weight $Y$ in a given incident chamber. The weight
$Y^\flat=(X,Y)$, ordered lexicographically, lies in that chamber
and projects weakly to $X$. Theorem~\ref{th:transfer} followed by
augmentation gives the desired groups of sections for $Y^\flat$.
If two fine left cells are comparable, their two-sided cells are
ordered in the same direction, so the grouping respects the order.

Here are details of passage to $Y$ in the case of $F_4$. Inside
each open chamber the partitions and the two-sided order are fixed
by \cite[Theorem~5.4]{BonSemi} and \cite[Proposition~5.2 and
Table~2]{Giso}. To pass between two points, first replace the
weights by integral points preserving their finite lists of signs
as in Lemma~\ref{lem:signs}. Join these points by a segment in the
chamber. Use the finite subdivision of Lemma~\ref{lem:signs} along
the segment. On each open subinterval the augmented bases agree.
At an internal endpoint, approach it lexicographically from each side.
The two-sided and one-sided partitions have not changed. Hence
\eqref{eq:algtransfer} and~\eqref{eq:lefttransfer} identify the
corresponding augmented integral modules on each side with those at
the endpoint. Composing gives the claimed isomorphisms. The order
in Table~2 of \cite{Giso} is labelled by constituents, which are
preserved by these isomorphisms. This proves the assertion for the
original $Y$. In particular, this upgrades the character assertion
in \cite[Theorem~5.4]{BonSemi} to the integral filtration.

For type $B$ the arbitrary-chamber statement is already
\cite[Theorem~4.9]{ZS}, and for the dihedral types it is
\cite[Proposition~5.1]{BonSemi}. In a one-parameter factor the
augmented bases on a ray agree, and at the origin one filters the
regular representation. For a product take tensor products of
filtrations, adding the tuples of steps in a linear extension of
the product order. The quotients are tensor products of the indicated
sections since each inclusion splits over $\Z$.
\end{proof}

\begin{example}[A reducible chamber column in type $F_4$]\label{ex:F4transfer}
Write the two positive weights as $a,b$, with $b>a$.
The open chambers on either side of $b=2a$ have a two-sided cell
with simple degrees $4,6,6,12,16$. A left cell in it can have
character $12_1+16_1+6_1$, in the notation of
\cite[Tables~1--2]{Giso}. For this left-cell character see
Section~\ref{sub:inputf}, \cite[\S7.4]{Gconstruct} and
\cite[\S22.27, Case~2]{LusztigBook}, with the ends interchanged
as necessary. In particular its rank is $34$.
At $b=2a$ the same five labels form a two-sided cell.
For example its size on both sides is
\[
 4^2+2\cdot6^2+12^2+16^2=488 .
\]
Refinement and preservation of labels identify these two-sided
cells as subsets. The map of~\eqref{eq:algtransfer} preserves their
whole integral multiplication. The other change at this wall
includes a group of degrees $1,2,8,9$ from four singleton families.
Its layer has rank $1+4+64+81=150$. The two situations have the
same projection formula.
\end{example}

\begin{example}[The six indices at equal weights]\label{ex:eight}
Return to the group of order eight in the introduction. Let
$s,t$ have equal positive weight at $X$ and make $s$ slightly
heavier at $Y$. By the formulas of Section~\ref{sub:dihedralinput}
and the equal-parameter dihedral relation
\cite[\S7]{LusztigBook},
\[
 \spc(c_{sts}^Y)=c_{sts}-c_s,\qquad
 \spc(c_{tst}^Y)=c_{tst}+c_t .
\]
Indeed the coefficient of $c_s$ in $c_sc_tc_s$ specializes
from $v^{b-a}+v^{a-b}$ to $2$, whereas at equality the
coefficient is $1$. The analogous coefficient in $c_tc_sc_t$
specializes from $0$. The table gives the vectors added inside
the six-element wall cell. The middle array is indexed by
the two rows and columns of a tensor section.
\[
\begin{array}{c|c|c}
 \text{fine indices}&\text{new vectors at the wall}&
                         \text{cumulative rank}\\ \hline
 sts&c_{sts}-c_s&1\\[2pt]
 s,st,ts,tst&
 \begin{pmatrix}c_s&c_{st}\\c_{ts}&c_{tst}+c_t\end{pmatrix}&5\\[3pt]
 t&c_t&6
\end{array}
\]
For the opposite direction interchange $s$ and $t$.
In particular the first integral line depends on the side.
\end{example}

\section{Cell data and simultaneous filtrations}\label{sec:flags}

At $X$ call a cell datum \emph{constant and supported on the cells}
if its basis is an $R$-basis of $M$, each basis vector has support in
one two-sided cell, and the order is a linear extension of the
two-sided order with each cell replaced by its own chain of labels.
We require all entries of a given label to lie in the same cell.
The terminology concerns Graham--Lehrer cellularity. There is no
idempotence condition on the layers of the Hecke algebra.
For an earlier construction of cell data from tabular algebras
of finite rank see \cite[Theorem~2.2.1]{GreenMartin}.
In the present setting the leading coefficient in a fixed
constant basis also gives a converse.

\begin{theorem}[A test on each cell ring]\label{th:criterion}
There is a constant cell datum supported on the cells with
anti-involution $*$ if and only if every $R\otimes J_\cc$ has a cell
datum for $t_w^*=t_{w^{-1}}$. For fixed ordered bases in the cells
the two assertions are equivalent. If the cell form for a label
of $J_\cc$ is $\beta$ and its cell representation is $\rho$,
the Hecke form on the same vectors is
\begin{equation}\label{eq:wallform}
             (u,v)\longmapsto\beta(u,\rho(\Phi_\cc)v).
\end{equation}
\end{theorem}
\begin{proof}
Start with the bases of the cell rings. Lift each by the coordinate
identification $t_x\mapsto c_x$. Terms in lower two-sided cells can
be discarded in the cell axiom. For the remaining terms use
\eqref{eq:ext} and the cell axiom for $h\cdot e_\cc$ in the extended
cell ring. The anti-involution is exact on the lifts. In a tensor
section the product is $x\Phi_\cc y$ by~\eqref{eq:sandwich}.
The ordinary product on that section gives~\eqref{eq:wallform}.

Conversely, restrict the Hecke datum to the quotient of one cell.
Apply its triangular action formula for $c_x$, $x\in\cc$, and take the
coefficient of $v^{\ba(\cc)}$ in that formula. The basis is constant,
so this gives the triangular action formula for left multiplication
by $t_x$. The column independence and the anti-involution are
unchanged. This proves the converse.
\end{proof}

\begin{theorem}[Moving a cell datum]\label{th:move}
Let $Y\to X$ be a weak specialization with two-sided refinement.
Suppose $Y$ has a constant datum supported on its cells. For each
basis vector $b$ in a fine two-sided cell $\dd\subseteq\cc$ take
\begin{equation}\label{eq:move}
                       p_\cc\spc(b).
\end{equation}
Order the wall cells by a linear extension of their order and,
inside each, retain the induced fine order. These vectors form a
constant datum supported on the wall cells. Its cell modules and
forms are the specialized modules and forms in the original datum.
The chain inside any wall cell refines the two-sided filtration
of Theorem~\ref{th:transfer} for the chosen order.
\end{theorem}
\begin{proof}
In~\eqref{eq:algtransfer} the images of an entire fine-cell basis are
a basis of the corresponding section. This uses invertibility over
$R$ of the change of basis inside $\dd$. The images are represented
by~\eqref{eq:move}. Inside each section, the original chain, its
triangular action and its multiplication descend by the isomorphism.
Lifting through the sections adds terms only from previous fine cells
and strictly smaller wall cells. Finally $p_\cc$ commutes with $*$,
so the lifted basis satisfies the exact involution axiom.
\end{proof}

\begin{remark}\label{rem:relative}
Specializing a cellular basis already gives a cellular basis.
The additional projection in~\eqref{eq:move} arranges that the
basis for every wall cell is contained in its own Kazhdan--Lusztig
coordinates. In particular one can make different admissible choices
of an incident chamber in different wall cells.
\end{remark}

\subsection{A common basis at split parameters}
Here $R$ is a domain. An $R$-submodule of a free module is
\emph{saturated} if the quotient is torsion-free. Suppose one has
isomorphisms of algebras with involution
\begin{equation}\label{eq:split}
 R\otimes J_\cc\simeq
   \prod_{\la\in\La_\cc}\End_R(P_\la),\qquad
 *|_\la=\operatorname{ad}_{B_\la},
\end{equation}
where $P_\la$ is finite free and $B_\la$ is a unimodular symmetric
bilinear form, so $B_\la(Tu,v)=B_\la(u,T^*v)$.
Write $M_\la$ for the copy of the indicated matrix block in $M$,
$\cc(\la)$ for its cell and $p_\la$ for its block projection.
In particular $M=\bigoplus_\la M_\la$. For a pair of distinct labels
put $\mathfrak b_{\mu\la}$ equal to the ideal of $R$ generated by the
matrix entries of
\[
 p_\mu L_{s,g}|_{M_\la},\quad p_\mu R_{s,g}|_{M_\la}
          \qquad(s\in S,\ g\in\Gamma).
\]
Changes of $R$-bases leave this ideal unchanged.

\begin{theorem}[Simultaneous cellularity]\label{th:all}
Under~\eqref{eq:split} the constant two-sided ideals are exactly
\begin{equation}\label{eq:arrow}
 U=\bigoplus_{\la}\mathfrak a_\la M_\la,\qquad
 \mathfrak b_{\mu\la}\mathfrak a_\la\subseteq\mathfrak a_\mu
       \quad(\mu\ne\la)
\end{equation}
for ideals $\mathfrak a_\la$ of $R$. Draw an arrow $\la\to\mu$
when $\mathfrak b_{\mu\la}\ne0$, and declare $\mu$ smaller along
this arrow. The arrows generate a partial order. Its lower sets
are in bijection with all saturated constant two-sided ideals.
One cellular basis is adapted to all of them simultaneously, including
the specialized two-sided lower ideals of every weak refinement of $X$.
\end{theorem}
\begin{proof}
By Corollary~\ref{cor:cuts}, $U_\cc$ is a two-sided ideal of a
product of matrix rings. Matrix units give the expression in
\eqref{eq:arrow}, and Corollary~\ref{cor:glue} gives exactly the
displayed inclusions. There are no arrows between distinct labels
in one cell by~\eqref{eq:ext}. All others strictly decrease the
two-sided order. Saturation is equivalent to each $\mathfrak a_\la$
being $0$ or $R$, which gives the assertion about lower sets.

In each free module take a basis $u_1,\ldots,u_{d_\la}$. The maps
\[
            x\longmapsto u_i B_\la(u_j,x)
\]
form a basis of the matrix block and $*$ interchanges $i,j$.
Use Theorem~\ref{th:criterion} or apply~\eqref{eq:ext} directly.
All off-block terms in a generator action follow the arrows, hence
the new partial order suffices. A specialized lower ideal is
saturated by unitriangularity. This proves the simultaneous assertion.
\end{proof}

Over a field, the saturated ideals in Theorem~\ref{th:all} are all
the constant two-sided ideals. Over $R$, the formula also describes
torsion in quotients. For a residue field obtained by reducing $R$
modulo a maximal ideal, \eqref{eq:split} remains valid and an arrow
disappears exactly when its ideal reduces to zero. This statement
keeps the parameter group fixed.

\begin{proposition}[Coefficient rings]\label{prop:good}
Condition~\eqref{eq:split} holds over the real splitting field
$F=\Frac(\Zwa)$ at every weight. More generally let $R\subset\R$
be a principal ideal domain with fraction field splitting $W$.
In this case the Schur coefficients $f_\la$ of the cell rings
belong to $R$ and~\eqref{eq:split} holds exactly when they are all
units of $R$. In particular for Weyl groups one may take
$\Z[1/\prod_\la f_\la]$.
\end{proposition}
\begin{proof}
Over the splitting field the cell rings form a split semisimple
algebra by Lemma~\ref{lem:generic}. Realize each simple as a minimal
left ideal. The restriction of the positive form
$\langle x,y\rangle=\tau(x^*y)$ gives an invariant nondegenerate
symmetric form there. Thus $*$ is the adjoint involution on each
block.

Take stable full $R$-lattices in these simples by applying $R\otimes J$
to the span of a field basis. These lattices are free since $R$ is a
principal ideal domain. Write $O=\bigoplus_\la\Mat_{d_\la}(R)$ in
the corresponding bases. With respect to the pairing
$(x,y)\mapsto\tau(xy)$ write $L^\#$ for the dual of a lattice $L$.
The dual-basis identity and the Schur expansion give
\begin{equation}\label{eq:conductor}
 O^\#=\bigoplus_\la f_\la\Mat_{d_\la}(R)
       \ \subseteq\ (R\otimes J)^\#=R\otimes J\ \subseteq\ O.
\end{equation}
This proves integrality and proves equality when the coefficients
are units. Conversely the dual of a split matrix order for this trace
is itself only if all coefficients are units.

In case of equality rescale the invariant form on each block so
its matrix $B$ is integral with entries generating the unit ideal.
Stability under $*$ gives $B^{-1}E_{ij}B$ integral for all matrix
units. Its entries are all products of an entry of $B^{-1}$ with an
entry of $B$ as the indices vary. Hence $B^{-1}$ is integral.
\end{proof}

\begin{example}[The origin]\label{ex:origin}
If $X=0$, the whole group is one cell and $J$ is the group ring in
a signed group basis. Here $f_\la=|W|/d_\la$ by the ordinary regular
trace. For $W$ of type $A_1$, the two lines $R(1+c_s)$ and $R(1-c_s)$
are saturated. Their sum has index two over $\Z$. No basis over
$\Z$ can contain both as coordinate submodules. Over $\Z[1/2]$ the
two lines give the two blocks in~\eqref{eq:split}.
\end{example}

\begin{corollary}[Constancy of the cell form up to a unit]\label{cor:forms}
Suppose~\eqref{eq:split} holds over a principal ideal domain $R$
as in Proposition~\ref{prop:good}. At a given generic label, any
two constant cellular data with saturated constant steps and the
same $*$ give isomorphic cell modules over $A$ and identify their
forms up to an element of $R^\times$.
\end{corollary}
\begin{proof}
Refine the two partial orders linearly. Each step adds a single
matrix block by generic split semisimplicity and
Theorem~\ref{th:all}. Projection identifies either corresponding
section with $A\otimes M_\la$, with the product and involution of
\eqref{eq:sandwich}. Indeed the sections have representatives entirely
in $M_\la$ and terms from other blocks of the preceding step disappear.
The resulting isomorphism of tensor sections is constant on the chosen
bases.

For clarity, over $\Frac(A)$ a bimodule identification of simple tensor
sections is $c\,T\otimes T$ for an intertwiner $T$ and a nonzero scalar
$c$, by the matrix-algebra form of Schur's lemma and the flip on the
second factor. Its entries lie in $R$. Taking ratios of tensor entries
with one common nonzero factor gives a scalar multiple of $T$ over
$\Frac(R)$. Clear denominators and make $T$ primitive over $R$.
The entries of $T\otimes T$ generate the unit ideal, so the adjusted
$c$ belongs to $R$. The determinant of the constant isomorphism is
a unit. Thus both $c$ and $\det T$ are units. Intertwining descends
to $A$ by freeness, and comparing the two products gives the asserted
unit on bilinear forms. This last argument is the tensor rigidity used
in \cite[Lemma~3.1 and Corollary~3.6]{ZBJ} and \cite{ZCrit}.
Here the constant identifications allow the argument over the
ground principal ideal domain.
\end{proof}

\section{Integral tensor sections in multiplicity-free cells}\label{sec:corners}

We now work in a finite Weyl group over $\Z$ and fix a two-sided
cell $\cc$. Let $J_0=J_\cc$, and index its left cells by $i$,
with idempotents $e_i$. Suppose their characters are multiplicity-free.
Write $H_i$ for the set of simple constituents of column $i$.
Thus $e_i$ has rank one on a simple $V_\la$ for $\la\in H_i$
and rank zero otherwise. Write $I_\la=\{i:\la\in H_i\}$.
The decompositions of Proposition~\ref{prop:good} give
\[
 \Q J_0=\bigoplus_\la\End_\Q(V_\la),\qquad
 \dim V_\la=|I_\la|,\qquad
 \rank_\Z e_iJ_0e_j=|H_i\cap H_j|.
\]
Here $\Q J_0=\Q\otimes_\Z J_0$. Choose an orthonormal real basis
on each $V_\la\otimes\R$ along the mutually orthogonal lines $e_iV_\la$,
using the form from Proposition~\ref{prop:good}. Write $E_{ij}^\la$
for its matrix units. In these coordinates $*$ is transpose.
For $x\in e_iJ_0e_j$ write $x_\la$ for its single entry in the
$\la$-block, and put it equal to zero if the block is absent.

\begin{lemma}[Corner norms]\label{lem:norm}
In each corner the corresponding subset $\mathcal B_{ij}$ of the
$t$-basis is orthonormal. For $x,y$ in this basis,
\begin{equation}\label{eq:norm}
 \sum_{\la\in H_i\cap H_j}\frac{x_\la y_\la}{f_\la}
       =\delta_{xy},\qquad
 \sum_{x\in\mathcal B_{ij}}x_\la^2=f_\la
       \quad(\la\in H_i\cap H_j).
\end{equation}
For any integral $x$ in the corner, $x_\la^2$ is a nonnegative
integer. If a nonzero entry at $\la$ occurs in each of the corners
$(i,j)$ and $(j,k)$, the square classes of their squared entries
multiply to the square class in $(i,k)$, in
$\Q_{>0}/(\Q^\times)^2$.
\end{lemma}
\begin{proof}
The idempotents select coordinate subsets, and $\tau(xy^*)$ gives
the first equality. The matrix with entries $x_\la/\sqrt{f_\la}$
is square, so its columns are orthonormal as well. An element of
$e_iJ_0e_i$ has rational eigenvalues in its one-dimensional
components. These are algebraic integers by the integral regular
action and hence integers. Apply this observation to $xx^*$.
For the last assertion choose rational vectors on the lines before
normalizing them. If the squared lengths are $q_i,q_j$ at $\la$,
then a nonzero squared entry is $q_i/q_j$ times a rational square.
\end{proof}

For a set $P$ of labels put
\[
 J_0[P]=J_0\cap\bigoplus_{\la\in P}\End_\Q(V_\la).
\]
This is the unique saturated ideal with the indicated rational span.
Choose a total order of the labels and let $P$ be the set strictly
before $\la$. The image of $e_iJ_0[P\cup\{\la\}]e_j$ on the
$\la$-line is $m_{ij}^\la\Z E_{ij}^\la$ for $i,j\in I_\la$,
where $m_{ij}^\la>0$. Indeed the line before normalization is rational
and the kernel of the projection is $e_iJ_0[P]e_j$. We call
$m_{ij}^\la$ the positive generator at this step. It is unchanged by
changing signs of the unit vectors. Transposition gives
$m_{ij}^\la=m_{ji}^\la$.

\begin{theorem}[An integral criterion]\label{th:corner}
A given order is a cellular order on $J_0$ for the specified
involution if and only if at every step
\begin{equation}\label{eq:rankone}
       (m_{ij}^\la)^2=m_{ii}^\la m_{jj}^\la\qquad(i,j\in I_\la).
\end{equation}
When this holds the form on that section can be taken diagonal
with entries $m_{ii}^\la$.
\end{theorem}
\begin{proof}
In any cellular chain the generic sections are simple matrix
algebras. The initial ideals are saturated, hence they are exactly
the $J_0[P]$. Suppose first that a section is a cell tensor
$\Delta\otimes\Delta$. Each $e_i\Delta$ has rank one for
$i\in I_\la$, and these summands split $\Delta$. Choose generators
$u_i$. The images of $u_i\otimes u_j$ are
$\pm m_{ij}^\la E_{ij}^\la$. The flip forces the signs for $i,j$
and $j,i$ to agree. Comparing
$(u_i\otimes u_j)(u_j\otimes u_i)$ with
$(u_j\otimes u_j)^2$ gives~\eqref{eq:rankone} after taking
absolute values.

Conversely write $r_i=\sqrt{m_{ii}^\la}$. A basis of the section
is $r_ir_j E_{ij}^\la$. Left multiplication by any $x\in J_0$
has coefficient $(r_i/r_k)x_{ki}^\la$ at row $k$ from row $i$,
independent of $j$. Here $x_{ki}^\la$ is the ordinary matrix entry
of $x$ in that block. These coefficients are integral since the
section is an integral ideal quotient. Transposition exchanges the
indices and the product has the stated diagonal form. Lift the
vectors for $i<j$ arbitrarily in their corners and take their
transposes for $j<i$. Every element of a diagonal corner is fixed
by $*$ because it is diagonal in every real block. Thus the diagonal
vectors also admit fixed lifts. The union of the lifts is an
integral basis by succession through the free quotients. This proves
all the cell axioms over $\Z$.
\end{proof}

\begin{example}\label{ex:two}
For two indices with diagonal generators $1,2$ and off-diagonal
generator $\sqrt2$, the four vectors are
$E_{11},\sqrt2 E_{12},\sqrt2 E_{21},2E_{22}$ in real coordinates.
Their cell form is $\operatorname{diag}(1,2)$. The square root comes
from the normalization of the two rational lines. Each vector is
the image of an integral class. For diagonal generators $2,2$ and
the same off-diagonal generator the criterion fails.
\end{example}

\section{An integral cell chain in type \texorpdfstring{$F_4$}{F4}}\label{sec:f4}

Take $0<a<b$ and $b\ne2a$. Exchanging the ends of the diagram
accounts for $a>b$. By the data in Section~\ref{sub:inputf},
there is just one two-sided cell with more than one simple label.
To distinguish the two degrees six, write
\begin{equation}\label{eq:Fletters}
\begin{array}{c|ccccc}
 \text{label}& A&B&C&D&E\\ \hline
 \text{representation}&4_1&6_1&6_2&12_1&16_1\\
 f&2&3&3&6&2
\end{array}
\end{equation}
in this section. Denote the three types of column by
\[
          U=\{A,E\},\quad V=\{B,D,E\},\quad W'=\{C,D,E\}.
\]
There are four columns of type $U$ and six of each of the other
types. Indeed the multiplicities of $A,B,C$ in the regular module
give these numbers. We use $\Z$ throughout.

\begin{lemma}\label{lem:Fcorner}
In the coordinates of Section~\ref{sec:corners}, up to independent
signs on the displayed coordinates of each corner, its lattice is
given by Table~\ref{tab:Fcorner}. The table applies also to distinct
columns of the same type.
\end{lemma}

\begin{table}[ht]
\centering
\small
\caption{The integral corners of the cell of size $488$.
All variables on the right are integers.}\label{tab:Fcorner}
\begin{tabular}{@{}cll@{}}
\toprule
Types & Coordinates & Lattice \\
\midrule
$U,U$ & $(A,E)$ & $(x,z)$ with $x\equiv z\pmod2$\\
$V,V$ & $(B,D,E)$ & $(x,y,z)$ with $x\equiv y\pmod3,\ y\equiv z\pmod2$\\
$W',W'$ & $(C,D,E)$ & $(x,y,z)$ with $x\equiv y\pmod3,\ y\equiv z\pmod2$\\
$U,V$ or $U,W'$ & $E$ & $\sqrt2\,z$\\
$V,W'$ & $(D,E)$ & $(\sqrt3\,y,z)$ with $y\equiv z\pmod2$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
We use both equalities of~\eqref{eq:norm}. In a corner joining
$U$ to $V$ or $W'$ the sole basis vector has squared $E$-entry $2$.
Consequently a nonzero squared $E$-entry between two $U$ columns
or between any two columns from $V,W'$ is a rational square by
Lemma~\ref{lem:norm}, using a column of the other kind as intermediate.
It is integral and at most $2$, hence equals $1$.

In a $U,U$ corner the two basis vectors must both have squared
$E$-entry $1$. Their squared $A$-entries are then $1$ as well.
Orthogonality gives the parity lattice. In a $V,W'$ corner the two
vectors have squared entries $(3,1)$ at $(D,E)$. Their relative
signs are opposite, giving the last row of the table. Using a column
of type $W'$ as intermediate shows that the squared $D$-entries in
a $V,V$ corner are rational squares whenever nonzero. The same holds
in a $W',W'$ corner.

For $V,V$ let $(b,d,e)$ be the three squared entries of a basis
vector. Then $2b+d+3e=6$. Two of the three vectors have $e=1$
and the third has $e=0$. As $d$ is a square, each of the first
two has $(b,d,e)=(1,1,1)$. The column sums of squares give
$(1,4,0)$ for the third. Orthogonality now gives, up to signs of
basis vectors and coordinates, the three rows
\[
             (1,1,1),\qquad (1,1,-1),\qquad (1,-2,0).
\]
They satisfy the indicated congruences and have absolute determinant
six, the index of that lattice. Interchanging $B$ and $C$ proves
the remaining row. No simultaneous choice of signs in different
corners is needed, since the positive generators are independent
of these signs.
\end{proof}

\begin{theorem}[The five-label order]\label{th:F4}
In the cell~\eqref{eq:Fletters} a total order gives an integral
cell datum for $*$ exactly when
\[
 \text{$E$ lies strictly between $A$ and $D$, and
       $D$ lies strictly between $B$ and $C$.}
\]
There are twelve such orders. In particular $A,B,E,D,C$ is one of
them.
\end{theorem}
\begin{proof}
At the step for a label, earlier coordinates are unrestricted and
later coordinates vanish. This is tested independently in each
corner. For $A,B,C$ the indices in $I_\la$ have a single type,
and Table~\ref{tab:Fcorner} gives the same generator for every pair
of indices of that type. For the $E$ step put $u=[A>E]$ and
$w=[D>E]$, with brackets denoting the indicator in the chosen
order. The matrix of positive generators, with repeated types
suppressed, is
\[
 \begin{pmatrix}2^u&\sqrt2&\sqrt2\\
                 \sqrt2&2^w&2^w\\
                 \sqrt2&2^w&2^w\end{pmatrix}.
\]
For example, if $D$ is earlier and $B$ later, one can choose the
$D$-coordinate to be a multiple of $3$ of either parity.
Thus~\eqref{eq:rankone} gives $u+w=1$. At $D$ the two types
$V,W'$ give the matrix
\[
 2^{[E>D]}
 \begin{pmatrix}3^{[B>D]}&\sqrt3\\ \sqrt3&3^{[C>D]}\end{pmatrix}.
\]
The second condition is now~\eqref{eq:rankone}. For the count,
take $A<E<D$ and $B<D<C$. There are three ways to insert $B$
before $D$ in $A,E,D,C$. Exchanging $B,C$ and reversing the order
give the other three choices of the two orientations, with the
same count.
\end{proof}

\begin{example}[The integral forms]\label{ex:fchain}
For the stated order the ranks, successive cumulative ranks and
forms of the \emph{cell ring} are
\[
\begin{array}{c|r|r|l}
\text{label}&\text{rank added}&\text{total}&\text{Gram matrix}\\ \hline
 A&16&16&2I_4\\
 B&36&52&3I_6\\
 E&256&308&I_4\oplus 2I_{12}\\
 D&144&452&I_6\oplus 3I_6\\
 C&36&488&I_6
\end{array}
\]
Here $I_j$ is the identity matrix of size $j$. For instance at $D$
the $V$ coordinate is unrestricted and the $W'$ coordinate must be
a multiple of $3$. The mixed generator is $\sqrt3$.
For the corresponding Hecke forms insert $\rho(\Phi_\cc)$ as
in~\eqref{eq:wallform}. Thus the integers in this table describe
the integral cell ring before the Hecke parameters are inserted.
\end{example}

\begin{corollary}\label{cor:four}
Every weight of type $F_4$ admits a constant cellular basis over
$\Z[\Gamma]$ supported on its two-sided cells. For each incident
chamber it can be chosen to refine that chamber's filtration.
\end{corollary}
\begin{proof}
At an open positive weight the other cells have one label and
$f=1$, so Proposition~\ref{prop:good} applies on each of them.
Apply Theorems~\ref{th:F4} and~\ref{th:criterion} on the remaining
cell. Transport across sign changes as in Section~\ref{sec:pre}.
Theorem~\ref{th:move} applied to an infinitesimal lift deals with
all faces, including both axes and the origin.
\end{proof}

\begin{remark}
At the origin Corollary~\ref{cor:four} gives a cellular basis of
$\Z W(F_4)$ for group inversion. On reduction modulo $2$ or $3$
it remains a cellular basis. The diagonal forms displayed in
Example~\ref{ex:fchain} belong to the open cell ring. They cannot
be used unchanged as Gram matrices for the group ring.
\end{remark}

\section{The integral lattices of classical wall cells}\label{sec:match}

We determine the entire lattice in each corner in type $B_n$ at
$b=ra$, $a>0$, $r\ge0$ integral, and in type $D_n$ at equal
positive weights. The proof uses the two formulas of
Section~\ref{sub:JM} for different purposes. Residues give
integral functions on the rows. Variation of $\ba$ detects the
size of a generator in a mixed corner. We treat type $D$ so that
its construction needs only the equal-parameter theory.

\subsection{Matchings and row functions}
In type $B$ order the $2d+r$ singles and colour them $+$ for
the first row and $-$ for the second. For a column $i$ the set
$H_i$ consists of the colourings with opposite signs at the
ends of each of its $d$ arcs and $+$ at the $r$ free vertices,
as in Section~\ref{sub:symbols}. Thus $|H_i|=f_\la=2^d$ for
$\la\in H_i$.

For clarity this includes $r=0$. Indeed, in~\eqref{eq:cross}
one has $J(B_n)=J(D_n)\rtimes C_2$. A column is induced from
the corresponding $D_n$ column since
\[
           J e_D=J\otimes_{J(D_n)}J(D_n)e_D .
\]
Each nonsplit constituent induces the two ordered lifts once
each, and a split constituent induces a single equal-row label.
This gives exactly the perfect matching rule with both colour
orientations, by Lemma~\ref{lem:Df}. For $n=2,3$ the same rule
follows from $D_2=A_1\times A_1$ and $D_3=A_3$. For $n=1$ at
$b=0$ it is the regular representation of $C_2$.

In type $D$ let the symbol have $2d+2$ singles. Fix the last
colour to be $-$ to choose a representative modulo simultaneous
reversal. Delete the last vertex and its arc. There remain $d$
arcs and one free vertex of sign $+$, with no arc enclosing it.
Conversely joining the free vertex to a new last vertex recovers
the original matching. In formulas using the reduced picture
we put $r=1$. Here too $|H_i|=f_\la=2^d$. Split type $D$
labels each occur alone with coefficient one.

In either type columns from different families have zero mutual
corners. Each family can be treated separately, since the sum
of its column idempotents is an integral central idempotent.
In what follows column occurrences are counted with repetitions.

For a set of sign vectors forming a Boolean cube of dimension $l$,
let $\mathcal W_l$ be the lattice of functions spanned over $\Z$
by all square-free products of its $l$ sign coordinates, including
$1$. Its matrix is the $l$-fold tensor power of
$\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$.
We call this the Walsh lattice. Replacing a sign $(-1)^b$ by its
bit $b\in\F_2$, we see that an invertible affine change of bits
preserves the lattice, since it permutes sign monomials up to signs.

\begin{lemma}[Row functions]\label{lem:group}
The diagonal corner $e_iJ_0e_i$, as a lattice of functions on
$H_i$, is $\mathcal W_d$ in the independent arc colours.
\end{lemma}
\begin{proof}
First take type $B$. Let $A_\la,B_\la$ be the two sets of
symbol entries of a bipartition $\la$, with the same sufficiently
large $N$ for all labels, and let $A_\varnothing,B_\varnothing$
be the two empty-partition rows with these lengths. By
\eqref{eq:JM}, summing each row of boxes as a geometric series,
the central element
\begin{equation}\label{eq:signed}
 q^{N-1}(q-1) Z_n+
 \left(\sum_{x\in A_\varnothing}q^x-
       \sum_{x\in B_\varnothing}q^x\right)1
\end{equation}
has scalar $\sum_{x\in A_\la}q^x-\sum_{x\in B_\la}q^x$ on
the simple $\la$. Its image under $\vphi$ of
Lemma~\ref{lem:generic} lies in $\Z[\Gamma]\otimes J$.
The coefficient of $q^x$ in this image is therefore an
\emph{integral central element} $z_x$ acting by
\[
           [x\in A_\la]-[x\in B_\la].
\]
Indeed this equality can be tested on the simple blocks over
$\Q$ and their scalar extensions, where the block projections
are constant. On $H_i$ the elements $e_i z_x$ give every arc
colour by choosing one end of each arc.

For type $D$ use this calculation in the auxiliary type $B$
algebra at $b=0$. The automorphism negating the generator of
the crossed product and fixing $J(D_n)$ exchanges the two
ordered lifts at augmentation. Hence it negates $z_x$, which
is zero on equal rows. For the final single $x_0$ the products
$-z_xz_{x_0}$ belong to $J(D_n)$ and recover the required
colours after normalization. This use of the crossed product
and residues at weight zero does not use a positive unequal
weight theorem.

We have proved the inclusion of $\mathcal W_d$ in the diagonal
corner. Under the form $2^{-d}\sum_{\la\in H_i}x_\la y_\la$ the
sign monomials are an orthonormal basis of their lattice. The
given corner is also unimodular for this form by
Lemma~\ref{lem:norm}. The inclusion is an equality.
\end{proof}

\begin{example}[Four singles on an axis]\label{ex:signs}
For $B_4$ at $b=0$ take the singles $0,1,2,3$ and arcs
$(0,1),(2,3)$. The four integral diagonal generators furnished
by~\eqref{eq:signed} are the restrictions of $1,z_0,z_2,z_0z_2$.
For the $D_4$ column only the even products are needed. Fixing
the sign at $3$ gives the two generators $1,-z_0 z_3$.
\end{example}

\subsection{Mixed corners}
Superimpose matchings $i$ above and $j$ below the ordered vertices,
using the reduced picture for $D$. A pair of coincident arcs is
a cycle of length two. Every component is an even cycle or a path,
with an isolated vertex counted as a path. A common colouring
exists precisely when every path has even length in edges. Indeed
the endpoints are forced to be positive. In this case there are
$r$ paths, the colours on each path are fixed, and the $l$ cycles
can be reversed independently. Thus
$H=H_i\cap H_j$ is an affine subcube of dimension $l$ in either
set of arc bits. Its coordinates can be chosen to be the signs
at the first vertices of the cycles.

For a common colouring $\la$ let $k_i(\la)$ count the arcs of
$i$ whose left endpoint is negative and let $k_{ij}(\la)$ count
cycles whose first vertex is negative.

\begin{lemma}[Counting orientations]\label{lem:turn}
For every compatible colouring,
\begin{equation}\label{eq:turn}
       k_i(\la)+k_j(\la)=d-l+2k_{ij}(\la).
\end{equation}
\end{lemma}
\begin{proof}
Consider a cycle with $2h$ vertices in their induced order.
Each perfect noncrossing matching on them joins opposite parities,
so the colours alternate by connectedness. Among the $2h$ arcs of
the cycle the number with negative left endpoint is $h+1$ if the
first vertex is negative and $h-1$ otherwise.

Here is a direct induction for that count. The case $h=1$ has two
copies of the same arc. Otherwise choose an adjacent upper pair
$u<v$, with lower partners $a,b$, respectively. Remove $u,v$
and join $a,b$ below. This contracts the cycle and preserves
noncrossing. Write $\epsilon$ for the negative indicator at $u$.
The indicators at $v,a,b$ are $1-\epsilon,1-\epsilon,\epsilon$.
The possible orders and the old and new contributions are
\[
\begin{array}{c|cc}
 &\text{three old arcs}&\text{one new arc}\\ \hline
 a<u<v<b&2-\epsilon&1-\epsilon\\
 b<a<u<v&1+\epsilon&\epsilon\\
 u<v<b<a&1+\epsilon&\epsilon .
\end{array}
\]
Thus the count drops by one. Deleting consecutive vertices leaves
the first colour unchanged, proving the induction.

For each path separately, append a last negative vertex and join
it to the two free ends, once on each side. The arcs are
noncrossing since no free vertex was enclosed.
If the path has $2h+1$ vertices, the closed cycle has first colour
positive, hence contributes $h$. The restored arcs contribute zero.
Sum the counts over the cycles and all paths to get~\eqref{eq:turn}.
\end{proof}

\begin{lemma}[One extreme coordinate]\label{lem:affine}
In type $B$, assume $H\ne\varnothing$. Let $\la_0$ have negative
first vertex on every cycle. Then the image at $\la_0$ of the
whole $(i,j)$ corner is $2^{(d-l)/2}\Z$ in orthonormal coordinates.
\end{lemma}
\begin{proof}
Use the infinitesimal chamber $b=ra+\epsilon$. Its positive
type $B$ cell datum is the signed datum of \cite[Lemma~5.6]{ZS},
with one simple label in each two-sided cell. Equivalently use
$f=1$ there and Proposition~\ref{prop:good}. Order its cells by
decreasing $\ba$, breaking ties arbitrarily. Transfer this datum
by Theorem~\ref{th:move} and take leading products by
Theorem~\ref{th:criterion}. This gives a cellular order on
the wall ring in which the label of a fine section is unchanged.
Indeed the section is the fine bimodule after augmentation, and the two
Lusztig maps identify its label by that very augmentation.
Consequently the necessity in Theorem~\ref{th:corner} applies
to this order.

Within a family the coefficient of $\epsilon$ in the formula of
Section~\ref{sub:JM}, up to a common additive constant, is
\[
               \sum_{\text{positive singles }x} w_x,\qquad
  w_x=\#\{\text{entries strictly larger than }x\},
\]
counting repetitions in the multiset. A double has a fixed
contribution. The $w_x$ strictly decrease with $x$. Changing an
arc from negative to positive at its left endpoint therefore
moves a label earlier in $H_i$. In a cycle the colours alternate
in the induced order, so changing a negative first vertex to
positive also moves a label earlier. Hence $\la_0$ is last in $H$.

At a label $\la\in H_i$ the diagonal generator in this cellular
order is $2^{d-k_i(\la)}$. Indeed restrict a Walsh function which
vanishes at all later labels to the face varying just the arcs
with positive left endpoint. The sum on this face is divisible by
$2^{d-k_i(\la)}$ and only the value at $\la$ remains. The product
of $1+x$ on these left signs $x$ attains the bound and vanishes
at every later label. By~\eqref{eq:turn},
$k_i(\la_0)+k_j(\la_0)=d+l$. Now~\eqref{eq:rankone} gives the
claim, since there are no later labels in the mixed corner.
\end{proof}

\begin{proposition}[The full corner]\label{prop:walsh}
If $H$ is empty the corner is zero. Otherwise the lattice on its
$2^l$ entries, up to independent signs of those entries, is
\begin{equation}\label{eq:walsh}
                  2^{(d-l)/2}\mathcal W_l .
\end{equation}
\end{proposition}
\begin{proof}
We use two facts about Walsh functions. Restriction to an affine
$l$-dimensional subcube of the $d$-cube maps $\mathcal W_d$ onto
$\mathcal W_l$. The functions in $\mathcal W_d$ supported on the
subcube restrict to exactly $2^{d-l}\mathcal W_l$. Indeed, after
an affine change fix the first $d-l$ coordinates to $+1$.
For the second assertion sum in these coordinates, and in the
opposite direction extend by multiplying by their factors $1+x$.

In type $B$, for any integral $y$ in the corner, $yy^*$ is in
the diagonal lattice and supported on $H$. Its restriction is the
list $(y_\la^2)_{\la\in H}$. Therefore
$2^{-(d-l)}(y_\la^2)_{\la\in H}$ is an integral Walsh function.
By Lemma~\ref{lem:affine} some vector $y$ of the orthonormal
corner basis has odd value in this scaled list at $\la_0$.
Indeed its entries at $\la_0$ divided by $2^{(d-l)/2}$, as
$y$ runs over the basis, generate $\Z$. All values of an integral
Walsh function have the same parity. They are thus positive
odd integers, of sum $2^l$ by~\eqref{eq:norm}. Each equals one.

For type $D$ there is a direct equal-parameter proof of the same
absolute values. By Lemma~\ref{lem:group} the diagonal basis must
be the sign monomials up to signs, since both are integral
orthonormal bases. Nonnegativity of the structure constants makes
these basis elements a group, with all squares $e_i$. Indeed a
product is a signed monomial and its sign relative to the given
basis must be positive. They act by permutations of the mixed
basis, since the action matrices and their inverses are nonnegative
and integral. The representation is multiplicity-free since the
diagonal characters on distinct colourings are distinct. It follows
that there is at most one orbit, by counting invariant vectors.
Thus on each coordinate the absolute value is constant across
the basis. Its square is $2^{d-l}$ by~\eqref{eq:norm}.

In either case take such a $y$ and adjust the coordinate signs.
Multiplication by the diagonal lattice gives the inclusion of
\eqref{eq:walsh} in the mixed lattice. Both are unimodular
for $2^{-d}\sum_{\la\in H}x_\la y_\la$, so equality follows.
\end{proof}

\subsection{An order on the colours}
For a colouring $\la$ put
\[
        h(\la)=\sum_{\substack{1\le k\le 2d+r\\
                                    \la(k)=-}}k .
\]
Use increasing $h$ and break ties arbitrarily.

\begin{theorem}[Integral matching order]\label{th:D}
The order by increasing $h$ is a cellular order on every cell ring
just described. Its form at $\la$ is diagonal with entries
$2^{k_i(\la)}$ for $i\in I_\la$. In particular type $D_n$ has a
constant cellular basis supported on its two-sided cells over
$\Z[\Gamma]$ for every weight.
\end{theorem}
\begin{proof}
Within $H_i\cap H_j$ reversing a cycle with negative first vertex
increases $h$. Indeed the negative positions move from the odd
places to the even places in the induced list of vertices.
The reverse change decreases $h$. Let $k=k_{ij}(\la)$. Among the
functions in $\mathcal W_l$ vanishing on all later colourings the
possible entries at $\la$ generate $2^k\Z$. To see divisibility,
restrict to the face obtained by varying precisely these $k$
cycles. All its other vertices are later. The sum on this face
of each sign monomial is divisible by $2^k$. To attain the bound
multiply the $k$ factors $1+\epsilon_q x_q$, with $x_q$ the
corresponding coordinate and $\epsilon_q$ its value at $\la$.
The product vanishes off the locus where these signs are fixed.
Every different point on that locus has smaller $h$. Signs on the
entries in~\eqref{eq:walsh} do not affect either the vanishing
condition or the positive generator.

Consequently
\[
 m_{ij}^\la=2^{(d-l)/2+k_{ij}(\la)},\qquad
 m_{ii}^\la=2^{k_i(\la)} .
\]
Lemma~\ref{lem:turn} gives precisely~\eqref{eq:rankone}.
Apply Theorem~\ref{th:corner}, then Theorem~\ref{th:criterion}.
For type $D$ use sign transport on the other ray and
Theorem~\ref{th:move} at the origin.
\end{proof}

\begin{example}[A pair of columns]\label{ex:arcs}
Consider the five positions below. They occur, for example, for
$B_6$ at $a=b$ with singles $0,1,2,3,4$, or for $D_9$ with singles
$0,\ldots,5$ after removal of the last one.
\begin{center}
\begin{tikzpicture}[x=1.12cm,y=0.84cm,thick]
\draw[blue!65!black] (0,0) arc (180:0:.5 and .77)
 (2,0) arc (180:0:.5 and .77);
\draw[red!65!black] (0,0) arc (180:360:1.5 and 1.25)
 (1,0) arc (180:360:.5 and .67);
\foreach \x/\s in {0/-,1/+,2/-,3/+,4/+}{
 \fill[white] (\x,0) circle (.155);
 \node at (\x,0) {$\s$};}
\node at (-.68,.62) {$i$};
\node at (-.68,-.62) {$j$};
\node[anchor=west,font=\small] at (4.42,0) {free};
\end{tikzpicture}
\end{center}
The first four vertices form one cycle. At the indicated colouring
$k_i=2$, $k_j=1$ and $k_{ij}=1$. The corresponding generators are
$4,2$ and $2\sqrt2$. Reversing the cycle gives $1,2$ and $\sqrt2$.
The two corner entries together have the parity condition of
$\sqrt2\,\mathcal W_1$.
\end{example}

\subsection{The two incident filtrations}\label{sub:flagsB}

In type $B_n$ take $0\le r<n$. Use $+$ and $-$ to denote
the lifts $b=ra+\epsilon$ and $ra-\epsilon$. At $r=0$ the
minus lift is obtained by the sign change on $t$. In both cases
use decreasing fine $\ba$ as the order on the chamber cells.
The two orders can be chosen opposite within each symbol family.
Indeed, for $r>0$ the symbol on the minus side uses row lengths
$N+r-1,N$ and remainder $a-\epsilon$. Relative to the unperturbed
symbol this drops the final zero of the first row and shifts
the other first-row entries by $-\epsilon$. The zero is present
for every label by the choice of $N$. Its deletion does not
change the counts of strictly larger entries at singles. Equal
entries contribute a fixed amount. Thus the coefficient in the
proof of Lemma~\ref{lem:affine} is reversed up to an additive
constant. At $r=0$ exchanging the components gives the same
reversal. Break ties in reverse order. This comparison refines
the opposite-order argument of \cite[\S3]{ZCrit}.

Let $\mathcal C$ be the set of cycles in a nonzero corner, and
identify a colouring with the subset $A\subseteq\mathcal C$ of
cycles starting with a minus sign. After the coordinate choices
of Proposition~\ref{prop:walsh}, put $c=2^{(d-l)/2}$ and let
$x_q$ be the sign of the first vertex of cycle $q$. We are
working in the constant lattice of a section. All the following
identities extend by scalars to its Hecke lattice.

\begin{theorem}[Two bases of one corner]\label{th:opp}
In the $(i,j)$ corner the two filtrations have adapted bases
\[
 g_A^+=c\prod_{q\notin A}(1+x_q),\qquad
 g_A^-=c\prod_{q\in A}(1-x_q),\qquad A\subseteq\mathcal C .
\]
The pairing $\langle u,v\rangle=\tau(uv^*)$ between the bases
is the incidence matrix of the subsets, given by
\begin{equation}\label{eq:inc}
                \langle g_A^+,g_B^-\rangle=[B\subseteq A].
\end{equation}
With the labels on the two sides identified, the intersection
of the two weak initial steps at $A$ is generated by
$c\,2^l\mathbf1_{\{A\}}$.
\end{theorem}
\begin{proof}
The steps are saturated intersections with rational coordinate
sums, by the proof of Theorem~\ref{th:corner}. Within this corner
the plus order extends inclusion, and the minus order extends
reverse inclusion by the weight comparison. The first product is
supported on the subsets of $A$, the second on its supersets.
Each collection is a basis since the replacements of $1,x$ by
$1,1\pm x$ are unimodular in one variable. Restriction to any
initial span now gives the claimed basis by triangularity.

If $B\subseteq A$, the two products are simultaneously nonzero
on $2^{|A|-|B|}$ points. Their product there is
$c^2 2^{l-|A|+|B|}$. Since $c^2=2^{d-l}$, the trace gives one.
Otherwise the supports are disjoint. Opposite initial coordinate
sets at $A$ meet just at $A$. The sum of an integral Walsh
function on the whole cube is divisible by $2^l$, and taking
one factor $1\pm x_q$ at every cycle attains this bound on
a single point.
\end{proof}

\begin{example}[The wall of ratio two in rank eight]
Take singles $0,\ldots,5$, pairs $(0,1),(2,3)$ and free
vertices $4,5$. In the diagonal corner the two cycles are the
repeated arcs. In the order $\varnothing,\{1\},\{2\},\{1,2\}$
of the subsets, the two bases are
\[
 \begin{array}{c|cccc}
       &\varnothing&\{1\}&\{2\}&\{1,2\}\\ \hline
 +&(1+x_1)(1+x_2)&1+x_2&1+x_1&1\\
 -&1&1-x_1&1-x_2&(1-x_1)(1-x_2)
 \end{array}
\]
and their pairing in this common index order is
$\left(\begin{smallmatrix}
1&0&0&0\\1&1&0&0\\1&0&1&0\\1&1&1&1
\end{smallmatrix}\right)$.
At $A=\{1\}$ the two weak steps have intersection
$4\Z\,\mathbf1_{\{\{1\}\}}$. Its nonzero coordinate ranges over $4\Z\subset\Z$.
\end{example}

\begin{corollary}[Comparison of Gram determinants]\label{cor:det}
Fix a label $\la$ of a type $B$ wall family, write
$\Phi_\la$ for the matrix of $\Phi_\cc$ on its block in
orthonormal coordinates, and put
\[
 D_+=\operatorname{diag}_{i\in I_\la}(2^{(d-k_i(\la))/2}),
 \qquad
 D_-=\operatorname{diag}_{i\in I_\la}(2^{k_i(\la)/2}).
\]
There are integral cellular bases refining the two filtrations
with respective Gram matrices
\[
 G_+=D_+\Phi_\la D_+,\qquad G_-=D_-\Phi_\la D_-.
\]
In particular, in the fraction field
\begin{equation}\label{eq:det}
 \frac{\det G_+}{\det G_-}
        =2^{\sum_{i\in I_\la}(d-2k_i(\la))}.
\end{equation}
For the transferred constant chamber data the determinant
identity holds up to sign.
\end{corollary}
\begin{proof}
The diagonal generators are $2^{d-k_i}$ and $2^{k_i}$ by
Theorem~\ref{th:opp}. Use the positive generators in the proof
of Theorem~\ref{th:corner}. The tensor vectors in the block
are $D_\pm E_{ij}D_\pm$. Inserting $\Phi_\la$ in their product
gives the displayed matrices. This derivation also proves
integrality of the entries despite the square roots in the
orthonormal coordinates. Proposition~\ref{prop:sandwich} permits
division of the determinants. In the same order, any other
constant datum has the same successive saturated lattices.
The tensor argument in Corollary~\ref{cor:forms} applies directly
to this common section, without any splitting assumption on
the other sections. Its constant change of the two tensor
factors is unimodular and its scalar is a sign.
\end{proof}

\section{Dihedral cells and the finite construction}\label{sec:finite}

\subsection{A polynomial basis in even dihedral type}
Let $W=I_2(2m)$ with $m\ge2$. Write $s$ for the heavier generator
and $t$ for the lighter, with $b=X(s)>a=X(t)>0$. Put
\[
 k_s=v^b+v^{-b},\qquad k_t=v^a+v^{-a},\qquad
 \zeta=v^{b-a}+v^{a-b}.
\]
Use the polynomials $S_h$ defined by
\[
 S_{-1}=0,\qquad S_0=1,\qquad S_{h+1}(z)=zS_h(z)-S_{h-1}(z).
\]
The middle two-sided cell has $4(m-1)$ elements. In its Hecke
quotient use the words $P_h=c_{s(ts)^h}$ for $0\le h\le m-2$
and put $P_{-1}=P_{m-1}=0$. Set $P_0=c_s$ in these coordinates.
The multiplication rules recalled in Section~\ref{sub:dihedralinput}
give
\begin{equation}\label{eq:cheb}
 c_sc_tP_h=P_{h+1}+\zeta P_h+P_{h-1},\qquad
 c_sP_h=k_sP_h .
\end{equation}
The four sets $c_t^iP_hc_t^j$, $0\le i,j\le1$, are precisely
the middle Kazhdan--Lusztig basis, and $*$ exchanges $i,j$.

\begin{proposition}\label{prop:dihedral}
Over $R=\Z[2\cos(\pi/m)]$ the middle cell has a constant cellular
basis with $m-1$ labels of degree two, in any prescribed order of
the roots of $S_{m-1}$. No inverse of a root difference is required.
\end{proposition}
\begin{proof}
Put $\mathcal E=A[z]/(S_{m-1}(z))$, where $A=R[\Gamma]$.
Identify $S_h(z)E_{ij}$ with $c_t^iP_hc_t^j$, indexing matrices by
$0,1$. The polynomials $S_h$ are monic and successive in degree.
Under this identification $*$ becomes transpose and the two
generator actions on the left are given by
\[
        c_s\colon\begin{pmatrix} k_s&z+\zeta\\0&0\end{pmatrix},
        \qquad
        c_t\colon\begin{pmatrix}0&0\\1&k_t\end{pmatrix}.
\]
Indeed~\eqref{eq:cheb} gives the second column of the first matrix.
The quotient product is $X_1\star X_2=X_1\Psi X_2$, where
\begin{equation}\label{eq:psi}
        \Psi=\begin{pmatrix}
            k_s&z+\zeta\\ z+\zeta&k_t(z+\zeta)
        \end{pmatrix}.
\end{equation}
For this identity, first use $P_h=S_h(c_sc_t-\zeta)P_0$ and
\eqref{eq:cheb} to multiply $P_hP_k$ and $P_hc_tP_k$.
The last entry uses $c_t^2=k_t c_t$.

The identity $S_h(2\cos\theta)=\sin((h+1)\theta)/\sin\theta$
follows by recursion. The roots of $S_{m-1}$ are the distinct
numbers $2\cos(j\pi/m)$ for $1\le j<m$, in $R$ by the cosine
recursion. Choose an enumeration $\xi_1,\ldots,\xi_{m-1}$ and put
\[
         g_j(z)=\prod_{k<j}(z-\xi_k),\qquad g_m=0\text{ in }\mathcal E.
\]
The $g_j$, $1\le j<m$, form a monic basis. The span starting at
$g_j$ is an ideal, since $zg_j=\xi_j g_j+g_{j+1}$. Read these
spans in increasing order of inclusion. The basis $g_jE_{uv}$
has the cellular triangularity by the generator matrices, with form
$g_j(\xi_j)\Psi(\xi_j)$ by~\eqref{eq:psi}. Its change from the
$S_h$-basis is over $R$. Reversing the enumeration gives any
desired order of addition.
\end{proof}

\begin{example}[Type $G_2$ and a double root after reduction]\label{ex:g2}
Here $m=3$ and $S_2=z^2-1$. With $\xi_1=1,\xi_2=-1$ the first
layer uses $(z-1)E_{ij}$, with form $-2\Psi(-1)$, and the second
uses $E_{ij}$ with form $\Psi(1)$. Over $\F_2$ the polynomial
becomes $(z-1)^2$. The two-step filtration persists and the first
form is zero. For $m=2$ the middle cell has just one label, with
form $\Psi(0)$.
\end{example}

\subsection{Odd dihedral type}
Let $W=I_2(2m+1)$ with $m\ge1$ and positive weight $a$.
There is a constant construction over
$\Zwa=\Z[2\cos(2\pi/(2m+1))]$ also in this case.

\begin{proposition}\label{prop:odd}
The middle cell ring in odd dihedral type, with its involution,
is a two by two matrix ring with transpose over
\[
   \Z[z]/\bigl(S_m(z)+S_{m-1}(z)\bigr).
\]
It has a cell datum over $\Zwa$.
\end{proposition}
\begin{proof}
By Xu's description \cite[Theorem~1.2 and Proposition~4.2]{Xu}, the
corner is the odd part of the Verlinde ring of index $2m+1$ and
the subregular ring is its two by two matrix ring. The based
isomorphism respects the involutions. In the presentation recalled
in Section~\ref{sub:dihedralinput} the ring is generated by $x$
with $S_{2m}(x)=0$ and the corner is generated by $x^2$. Put
$z=x^2-2$. The recursion gives
\[
       S_{2h}(x)=S_h(z)+S_{h-1}(z).
\]
Thus the asserted presentation follows from monicity and the rank.
The $m$ roots of $S_m+S_{m-1}$ are
$2\cos(2j\pi/(2m+1))$ for $1\le j\le m$. They lie in $\Zwa$.
The same successive monic products as in
Proposition~\ref{prop:dihedral}, multiplied by the four matrix
units, give the cellular basis.
\end{proof}

\section{Equivariant kernels for the exceptional Weyl groups}\label{sec:equiv}

The column of multiplicity two in type $E_6$ and the larger
multiplicities in $E_8$ call for a version of the lattice argument
which does not assume one-dimensional weight spaces. We first state
the criterion, then use the finite sets in the theorem of Losev
and Ostrik recalled in Section~\ref{sub:LO}.

\subsection{A tensor criterion with multiplicities}
Let $\mathcal O$ be a free integral order in a split semisimple
rational algebra $\prod_\la\End_\Q(V_\la)$ with involution adjoint
to nonsingular symmetric forms $B_\la$. Order its simple labels and
intersect the order with successive initial sums, as in
Section~\ref{sec:corners}. The image of an initial ideal on its last
block is called its section lattice. Use the identification
\begin{equation}\label{eq:out}
   V_\la\otimes V_\la\longrightarrow \End_\Q(V_\la),\qquad
   u\otimes v\longmapsto uB_\la(v,-).
\end{equation}

\begin{lemma}\label{lem:tensor}
If every section lattice is $c_\la L_\la\otimes L_\la$ under
\eqref{eq:out}, for a nonzero rational scalar $c_\la$ and a full
lattice $L_\la$, the order has a cellular basis with that order of
labels and that involution. This test is unchanged by a common
rational change of coordinates on the two tensor factors, including
a separate change on each summand of a direct sum.
\end{lemma}
\begin{proof}
Choose a lattice basis. The resulting matrix of tensors has a flip
and integral left action independent of the second index, since
the section lattice is stable. For the lifts proceed by induction.
Suppose the preceding ideal already has a basis permuted by $*$.
For a fixed class with lift $x$, $x^*-x$ lies in that ideal and
is skew. Every skew element there has the form $y-y^*$, by grouping
the two-element orbits of the basis. Now $x+y$ is a fixed lift.
Lift a nonfixed pair by choosing one lift and its image under $*$.
This completes the induction without division by two. The last
assertion follows by transporting the lattice.
\end{proof}

\subsection{Character evaluations}
For a finite group $G$ acting on a finite set $\Omega$ write
$K_G(\Omega\times\Omega)$ for the Grothendieck ring of equivariant
complex vector bundles on ordered pairs, with convolution and dual
transpose as in Section~\ref{sub:LO}. For a virtual bundle $D$ and
$g\in G$ put
\[
 D(g)_{xy}=\tr(g,D_{xy})\qquad(x,y\in\Omega^g).
\]
Evaluation is multiplicative because in the sum over the intermediate
point only fixed points contribute to the trace. Throughout the
examples below all pair stabilizers have real integer characters.
Thus dual transpose becomes ordinary transpose at each $g$.

\begin{lemma}\label{lem:evaluation}
In the cases of Table~\ref{tab:LO}, evaluation at one representative
of each conjugacy class gives a rational algebra isomorphism
\begin{equation}\label{eq:fixed}
 \Q\otimes K_G(\Omega\times\Omega)
    \simeq\prod_{[g]}\End_{\Q C_G(g)}\Q[\Omega^g].
\end{equation}
The integral image is obtained by requiring, at each pair $(x,y)$
up to simultaneous translation, that the function on
$G_x\cap G_y$ given by the entries be a virtual character.
These conditions are independent at distinct pair orbits.
\end{lemma}
\begin{proof}
A bundle on a single orbit is given by a representation of the
stabilizer of one point. Rational virtual characters of each
stabilizer span its rational class functions, by the ordinary
character orthogonality relations and integrality of the character
tables here. An invariant function of a triple $(x,y,g)$ with $g$
fixing the pair can be read either by the orbit of $(x,y)$ or
by the conjugacy class of $g$. This proves both statements.
\end{proof}

A rational factor for a fixed $g$ in~\eqref{eq:fixed} may have
several simple labels. The multiplicity spaces carry symmetric
forms induced by the permutation inner product, with transpose as
in~\eqref{eq:out}. In particular a scalar multiple of a Young
permutation endomorphism order, with the ordinary dominance
filtration, gives tensor sections by the codeterminant theorem
of Section~\ref{sub:Young}. We always take dominant partitions first.
Repeated copies of an orbit cause no change in the argument.
Indeed one repeats the corresponding summand of each lattice
and the corner between two copies is the same as between their
originals.

\begin{proposition}\label{prop:small}
The cell rings of types $E_6,E_7,E_8$ with component group
$1$, $S_2$ or $S_3$ are cellular over $\Z$.
\end{proposition}
\begin{proof}
The trivial group gives a matrix ring. In the exceptional two-label
case the based ring is a matrix ring over $\Z[C_2]$ with transpose
and inversion. For a generator $u$ the basis $1+u,1$ is cellular
on this coefficient ring. Use the two corresponding sets of
matrix units.

In the other cases take the kernel model. The orbits for $S_2$
and $S_3$ are Young orbits. For $S_3$ add the class of three-cycles
first. Its fixed points are the one-point orbits. At a pair of these
points, the virtual characters supported on three-cycles take exactly
the values $3\Z$ there. Indeed the trivial inner product forces
divisibility by three, and the class function with value three is
integral by the character inner products. Thus this section is
three times a full matrix lattice. Next add the transposition class.
With value zero at the identity its entries are even. Every even
entry can be realized separately by a difference of the trivial
and sign characters on the pair stabilizer. The centralizer acts
trivially on the fixed points, so the section is twice a matrix
lattice. For $S_2$ start with this same transposition step.
Finally the dimension map at $1$ gives the full Young permutation
endomorphism ring, since one can use trivial fibres on each orbit.
Apply Lemma~\ref{lem:tensor}.
\end{proof}

\begin{example}[The family of $80_s$ in $E_6$]\label{ex:E6}
The $S_3$-set consists of $10$ points, $50$ copies of the natural
three-point set and $20$ regular orbits
\cite[Example~6.17(d)]{LO}. The two nonidentity classes give
matrix sizes $10$ and $60$. At the identity the multiplicities
of the trivial, standard and sign representations are $80,90,20$.
The five cell modules therefore have these degrees in the order
$10,60,80,90,20$. The two copies of the standard representation
in each regular orbit enter a single multiplicity space.
\end{example}

\section{The family with component group \texorpdfstring{$S_5$}{S5}}\label{sec:S5}

Put $G=S_5$. Its set $\Omega$ in the large family of $E_8$ is a
union of the six Young orbits of types $5,41,32,311,221,2111$
and the orbit $P$ of a partition into two unordered pairs and a
singleton. This last stabilizer is dihedral of order eight. Label
the last three Young orbits by
\[
                   V=311,\qquad U=221,\qquad T=2111 .
\]
Thus $V$ records two ordered singletons, $U$ records two ordered
pairs of disjoint letters and the remaining singleton, and $T$
records three ordered singletons. The map $U\to P$ forgets the
order of the pairs. For now take one copy of each orbit.

Let $t=(12)$, $q=(12)(34)$ and $r=(123)$. For $t$ use the
partition labels of $S_3$ on its three fixed letters. For $r$ use
those of $S_2$ on its two fixed letters. At $q$ the two nontrivial
characters needed are $\alpha$, the sign of the permutation of
the five letters restricted to $C_G(q)$, and $\beta$, the sign
of the permutation of the two pairs of $q$. Denote the trivial
character there by $0$. Write $(g,\nu)$ for the simple label of
the fixed-point endomorphism algebra indexed by $\nu$.
A class with just one label is written by its cycle lengths,
omitting fixed points.

\begin{theorem}\label{th:E8}
The ring $K_{S_5}(\Omega\times\Omega)$ with dual transpose has an
integral cell datum. One order of its seventeen sections, from
the smallest ideal upwards, is
\begin{equation}\label{eq:S5order}
\begin{gathered}
 (5),\ (4),\ (3,2),\ (r,2),\ (r,11),\
 (q,\alpha),\ (q,0),\ (q,\beta),\\
 (t,3),\ (t,21),\
 (1,5),\ (1,41),\ (1,32),\
 (1,221),\ (1,311),\ (t,111),\ (1,2111).
\end{gathered}
\end{equation}
The order works for arbitrary positive multiplicities of the seven
orbit types.
\end{theorem}

\begin{table}[ht]
\centering\small
\caption{Dimensions of the summands of the multiplicity spaces.
The entry in row $(g,\nu)$ and column $X$ is the multiplicity of
$\nu$ in $\Q[X^g]$. The last column includes all copies.}\label{tab:S5}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
&$5$&$41$&$32$&$V$&$U$&$T$&$P$&$E_8$ degree\\
\midrule
$(5)$&1&0&0&0&0&0&0&420\\
$(4)$&1&1&0&0&0&0&1&1344\\
$(3,2)$&1&0&1&0&0&0&0&2016\\
$(r,2)$&1&1&1&1&0&0&0&3150\\
$(r,11)$&0&1&0&1&0&0&0&1134\\
$(q,\alpha)$&0&0&0&0&0&0&1&168\\
$(q,0)$&1&1&1&0&1&0&2&4200\\
$(q,\beta)$&0&0&1&0&1&0&0&2688\\
$(t,3)$&1&1&2&1&2&1&1&7168\\
$(t,21)$&0&1&1&2&2&2&1&5600\\
$(1,5)$&1&1&1&1&1&1&1&4480\\
$(1,41)$&0&1&1&2&2&3&1&5670\\
$(1,32)$&0&0&1&1&2&3&1&4536\\
$(1,221)$&0&0&0&0&1&2&1&1400\\
$(1,311)$&0&0&0&1&1&3&0&1680\\
$(t,111)$&0&0&0&1&0&1&0&448\\
$(1,2111)$&0&0&0&0&0&1&0&70\\
\bottomrule
\end{tabular}
\end{table}

For the actual family the orbit multiplicities in table order are
\[
            (420,756,1596,378,1092,70,168)
\]
by \cite[Example~6.17(d)]{LO}. The last column is obtained by
multiplying each row by this vector. Its sum of squares is
$202\,671\,840$, the rank of the integral order in this family.

Here are conventions for the proof. In each step the earlier
coordinates in~\eqref{eq:S5order} are free and all later coordinates
are zero. By Lemma~\ref{lem:tensor} we need to identify just the
lattice on the current block. We give the details of the integral
indices, since the rational decompositions in Table~\ref{tab:S5}
alone do not suffice. The table follows by taking fixed ordered
blocks in each Young orbit and using Young's rule. On $P$ a fixed
point is a preserved matching of the four letters outside its
singleton. At the identity use
\[
 \Q[P]=\operatorname{Ind}_{S_4}^{S_5}
                \bigl([4]\oplus[22]\bigr),
\]
where $[\nu]$ is the ordinary simple of shape $\nu$. Indeed on four
letters the three matchings give the trivial module and the
two-dimensional module. The branching rule gives the displayed
column. These descriptions also show that all fixed-point
endomorphism algebras in~\eqref{eq:fixed} are split over $\Q$.

\subsection{Cycles of lengths at least three}
Pair stabilizers between two Young orbits are Young subgroups.
For pairs involving $P$ the only further possibilities are a
dihedral group of order eight, the four-group consisting of the
identity and the three double transpositions on four letters, and
a group generated by a double transposition. Indeed a stabilizer of
a matching fixes its singleton and can interchange its two pairs.
Intersecting with an ordered block stabilizer allows the interchange
only when the two pairs have the same block counts. If both pairs
are divided between two blocks, just a simultaneous interchange
can remain. Two distinct matchings of the same four letters have
the four-group as common stabilizer. With different singletons the
common stabilizer fixes at least two letters and is trivial or
generated by a transposition. This proves the list.

For a five-cycle the value is a multiple of five, by character
orthogonality. For a four-cycle the relevant centralizer in any
pair stabilizer has order four. The possible earlier contribution
of a five-cycle has relatively prime denominator, so the value at
a four-cycle is a multiple of four. An element of type $(3,2)$
generates a cyclic group of order six. Restricting to this group
gives a character supported on the two generators, with equal
values. Its inner product with a faithful linear character forces
divisibility by six. In each case the bound is attained by the
class indicator times the centralizer order, since all irreducible
character values are integers. The centralizers act trivially on
the fixed points in these three cases. Hence the first three
sections are respectively $5,4,6$ times full matrix lattices.

At $r$ restriction to its cyclic subgroup forces divisibility by
three. The centralizer of $r$ in a pair stabilizer has order three
or six. In the latter case the class function of value three on
both the three-cycle class and the $(3,2)$ class, zero elsewhere,
is integral. Its inner product with an irreducible character is
half the sum of the two values, an integer since the two elements
differ by a commuting involution. In the former case use three times
the class indicator. Thus the two $r$ steps come from three times
the permutation endomorphism order for $S_2$ on the remaining
letters. Apply the Young filtration.

\subsection{Double transpositions}
In $\Omega^q$ a Young orbit contributes either fixed points or a pair
exchanged according to $\beta$. The three points of $P^q$ consist
of the matching $p_0$ formed by the two pairs of $q$, and the
other two matchings $p_+,p_-$ exchanged according to $\alpha$.
For a pair of Young points the attainable entries are $4\Z$.
Indeed restricting to the two commuting transpositions gives
divisibility by four. If the centralizer in the stabilizer has
order four, use the scaled class indicator. If it has order eight,
use value four on the double transpositions and two on the
four-cycles. The inner products are integral since a four-cycle
and its square have character values of the same parity.

Between a Young point and $P^q$, the entries at $p_0$ are multiples
of four and those at $p_\pm$ are multiples of two. They can be
chosen independently subject to invariance. To see this, the only
case coupling these entries is the dihedral stabilizer. In it write
$z$ for the central double transposition and $w$ for either of the
two noncentral ones. For a character zero at the identity and
at transpositions, the possible pairs of values at $(z,w)$ are
$4\Z\oplus 2\Z$. For example the four linear characters have
independent signs on a transposition and $w$, and all take value
one at $z$. The two-dimensional character has values
$(2,0,-2,0)$ at $(1,t,z,w)$. The two zero conditions on an
integer combination give the asserted lattice. For the smaller
stabilizers the assertion follows from the four-group generated
by two transpositions at $p_0$, and the order-two group at $p_\pm$.

Between two copies of $P^q$ the matrix, with coordinates
$p_0,p_+,p_-$, is
\begin{equation}\label{eq:qblock}
 \begin{pmatrix}
 4a&2b&2b\\ 2c&2d&2e\\ 2c&2e&2d
 \end{pmatrix},
 \qquad a,b,c,d,e\in\Z,\qquad b+c+e\equiv0\pmod2 .
\end{equation}
The diagonal assertion is the dihedral calculation just made.
On two different matchings the stabilizer is the four-group of
double transpositions. A virtual character vanishing at the
identity has values $2b,2c,2e$ there precisely under the displayed
parity condition, by its four linear characters.

We can now read the three tensor sections. In the $\alpha$ section
only the difference line of $p_+,p_-$ occurs. Killing the trivial
component imposes $a=b=c=0$ and $d=-e$ in~\eqref{eq:qblock}.
Hence the eigenvalue $2(d-e)$ runs through $8\Z$.
For the trivial component kill the $\beta$ block. Use the unit
vectors along singleton orbits and normalized sums on two-point
orbits. The matrix lattice has independent entries
$r_i r_j\Z$ with
\[
\begin{array}{c|c}
\text{trivial line}& r_i\\\hline
\text{Young singleton or }p_0&2\\
\text{sum on a Young pair}&2\sqrt2\\
\text{sum on }p_+,p_-&\sqrt2 .
\end{array}
\]
For the last line one can prescribe $d+e$ and still choose $e$
to realize the parity required by $b,c$. On two Young pairs the
vanishing of the difference block forces all four entries equal.
Finally the $\beta$ section is $4$ times a full matrix lattice on
the difference lines of the Young pairs. These are tensor sections.
Equivalently one can use unnormalized sums throughout, giving a
rational basis in~\eqref{eq:out}.

\subsection{The transposition and identity together}
With the dimension at $1$ zero, the full image at $t$ is twice
the integral endomorphism order for $S_3$ on $\Omega^t$. Indeed
the trace of an involution has the parity of the dimension, and
the differences of trivial and sign characters give the even
entries separately. In a Young stabilizer use the sign on one
factor at a time. In a dihedral stabilizer the transpositions are
conjugate. The fixed sets are Young $S_3$-sets, including the
three-point set from $P$. Thus the first two transposition steps
give twice the ordinary tensor sections for $3,21$. Keep the sign
component for later.

The remaining lattice can be described in just two coordinates.
Let
\[
  \mathcal A=\End_{\Z S_5}\Z[\Omega],\qquad
  \mathcal S=\End_{\Z}(\Z^{\{V,T\}}).
\]
The second coordinate uses the alternating lines on the two
regular $S_3$-sets $V^t,T^t$, with compatible choices of signs.
For $M\in\mathcal A$ let $\sigma(M)$ be the action on these
lines of its submatrix on $\Omega^t$. Its entries are integers.
The image after the two transposition steps, in identity and
remaining sign coordinates, is exactly
\begin{equation}\label{eq:glueS5}
 \mathcal L=\{(M,N)\in\mathcal A\oplus\mathcal S:
                    N\equiv\sigma(M)\pmod2\}.
\end{equation}
Trivial fibres lift $M$ with $N=\sigma(M)$. The kernel of the
dimension projection has image $2\mathcal S$, by the preceding
paragraph and the fact that maps between the regular orbits have
arbitrary integral action on their alternating lines. This proves
\eqref{eq:glueS5}. If a kernel on $\Omega$ factors through a
permutation set $Z$, its restriction to fixed points factors
modulo two through $Z^t$. The intermediate nonfixed points occur
in pairs with equal contributions. In particular the sign
coordinate is even if $\Q[Z^t]$ has no sign constituent.
For this last assertion use the integral restrictions of the two
factors and evaluate the alternating vectors before reducing.

\begin{example}\label{ex:glue}
In the $(T,T)$ corner the identity kernel has sign coordinate one.
The kernel which keeps the first two ordered singletons and sums
over the third also has sign coordinate one, since above a fixed
ordered pair just one completion is fixed by $t$. The second
kernel factors through $V$, so it kills the simple of shape
$2111$. This permits the sign coordinate to be introduced before
that last simple.
\end{example}

\subsection{The seven remaining steps}
We prove the tensor assertion in~\eqref{eq:glueS5} by comparing
indices with the ordinary dominance filtration on the Young
orbits. For a partition $\nu$ write $M^\nu$ for the Young permutation
lattice. Denote its multiplicity lattice in the orbit $i$ by
$L_i^\nu$. Our normalization is that the ordinary $\nu$ section is
$L_i^\nu\otimes L_j^\nu$, given by products of maps
\begin{equation}\label{eq:codpair}
    F_i F_j^{\rm tr},\qquad F_i\colon M^\nu\to M^i,
\end{equation}
as in Section~\ref{sub:Young}. Thus $L_\nu^\nu$ is generated by
the identity on the single copy of $[\nu]$ in $M^\nu$.
Here $\mathrm{tr}$ in a superscript denotes matrix transpose in the
permutation bases. We compare lattices in the same rational
multiplicity coordinates, so the common form normalization in
\eqref{eq:codpair} cancels.

Pull a kernel back to $U$ in each $P$ argument.
The resulting matrices are precisely those invariant under the
swap $\iota$ of the two ordered pairs in that argument. Rationally
this is an injective congruence on the two legs, acting on the
fixed summands. By Lemma~\ref{lem:tensor} we may do all lattice
comparisons in these coordinates.

\begin{lemma}\label{lem:upper}
At $5,41,32$ in~\eqref{eq:glueS5} the sections are the ordinary
tensor sections with the fixed sublattice on each $P$ leg.
In a corner involving $P$, the remaining identity section at $221$
is twice the ordinary tensor lattice, using $L_U^{221}$ for $P$.
\end{lemma}
\begin{proof}
In the first three sections the ordinary maps through $M^\nu$
give sign coordinate zero modulo two, since the fixed set of
the orbit of type $\nu$ has no sign constituent. For a $P$ leg
we also need integral fixed lifts. For $5$ take the all-ones map.
In shape $41$ the two maps testing whether a marked letter is in
the first or second pair form an integral basis modulo constants,
and are interchanged. In shape $32$ use the maps testing whether
the marked two-set is the first or second pair. To see integrality,
denote the five orbit indicators for a two-set in an ordered
partition $(A,B,\{c\})$ by $x_A,x_B,y,u,v$. They refer respectively
to $A,B$, one letter in each pair, and the cases containing $c$
and one letter of $A,B$. Modulo the preceding sections we have
\[
 x_A+x_B+y+u+v=0,\qquad
 2x_A+y+u=0,\qquad 2x_B+y+v=0 .
\]
These relations come from the constant and the two letter-count
maps. They express $y,u,v$ integrally in $x_A,x_B$. The quotient
has rank two, so $x_A,x_B$ form a basis and the swap interchanges
them. The sums therefore lift the fixed generators. Taking the
fixed lattice one leg at a time gives all the tensor invariants.

The swap acts by $+1$ at $221$ and by $-1$ at $311$ in $M^U$,
by the decomposition of $M^P$. For the lower inclusion at $221$
take
\begin{equation}\label{eq:pairnorm}
                  F_i(1+\iota)F_j^{\rm tr},
               \qquad F_i\colon M^U\to M^i ,
\end{equation}
using the identity in any unfolded $P$ leg. These matrices descend
to products through $P$, so they satisfy the sign condition and
kill $311,2111$. They give twice the ordinary tensors.
For the reverse inclusion it is enough to consider invariance on
one $U$ leg, with other argument $U$ or $T$. Two-element orbits
of orbit indicators under the swap give doubles at $221$. A fixed
indicator requires equal intersection counts on the two rows of
size two. This is impossible against $T$. Against $U$ it means
the singletons coincide and the pairs cross, with one letter in
each intersection. This indicator is the kernel for equality of
the singleton minus $1+\iota$. Its first term factors through
$41$, so the $221$ coordinate is a double as well. This also
applies to two unfolded $P$ legs.
\end{proof}

It remains to analyze the Young corners at $221,311$. Write
\[
 r_i=[M^i:221],\qquad n_i=[M^i:311],\qquad
 b_i=[\Q[i^t]:111],
\]
where brackets mean ordinary multiplicities. Outside $V,U,T$
they are zero on the Young orbits, and in the order $V,U,T$ they are
\begin{equation}\label{eq:indices}
          r=(0,1,2),\qquad n=(1,1,3),\qquad b=(1,0,1),
          \qquad n_i=r_i+b_i .
\end{equation}

\begin{lemma}\label{lem:half}
In the Young corners there are the following inclusions into the
successive image lattices for~\eqref{eq:S5order}.
\begin{enumerate}
\item At $221$ the image contains
$2(L_i^{221}\otimes L_j^{221})$.
\item At $311$ it contains $\tfrac12(L'_i\otimes L'_j)$, where
$L'_i\subseteq L_i^{311}$ has index $2^{b_i}$.
\end{enumerate}
\end{lemma}
\begin{proof}
The first inclusion is~\eqref{eq:pairnorm}. For the second, realize
$[311]$ as the exterior square of the sum-zero subspace in $\Q^5$.
Write $a_x$ for the orthogonal projection of the $x$th unit vector
to this subspace and $a_A=\sum_{x\in A}a_x$. The copies in $V,U$
are described by the equivariant vector-valued functions
\[
  (x,y)\longmapsto a_x\wedge a_y,\qquad
  (A,B)\longmapsto a_A\wedge a_B.
\]
The incidence map $F\colon M^V\to M^U$ summing over $x\in A,y\in B$
takes the first function to the second. Their squared norms
summed over the respective sets are
$20\cdot(3/5)$ and $30\cdot(4/5)$. Thus $F^{\rm tr}F$ is twice
the identity on the $311$ copy. Products through $U$ at this label
have a factor $1/2$ when the vectors are measured by composition
with $F$ in the normalization~\eqref{eq:codpair}. Indeed
$FF^{\rm tr}$ is also twice the identity on the corresponding
copy in $M^U$.

Here are the lattices furnished by those compositions. In $V$ we
obtain twice the generator by $F^{\rm tr}$. In $U$ the second
function is a generator of $L_U^{311}$, since summing the first
over any one orbit of the stabilizer of $(A,B)$ gives zero or
this function up to sign. In $T$, with ordered singletons $x,y,z$,
an integral basis of $L_T^{311}$ consists of the three cyclic
wedges
\[
           a_x\wedge a_y,\qquad a_y\wedge a_z,\qquad a_z\wedge a_x .
\]
Indeed each is obtained by forgetting a singleton and every orbit
sum is an integral combination of these, since the remaining pair
has vector $-a_x-a_y-a_z$. Composing via $U$ gives their differences
by joining two singletons into a pair and using the remaining
two-letter block as the other pair. Twice each wedge occurs by
using $F^{\rm tr}F$. These vectors span the index-two sublattice of
even coordinate sum. Taking the indicated sublattices gives the
indices $2^{b_i}$. All the products used factor through $U$, so
they have even sign coordinate at $t$ and kill $2111$.
This proves the second inclusion.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:E8}]
The sign step at $t$ after $311$ has a full integral matrix
lattice on the two lines at $V,T$. Indeed use the identity on $V$
and the pullback from $V$ to $T$ forgetting the third singleton.
At $t$ the latter map identifies the two regular sets. Products of
these maps and their transposes give the four matrix units on the
sign lines, and the corresponding kernels kill $2111$ at the
identity. Trivial fibres provide the lifts. At the last step $2111$
one has the full ordinary section, since there is no remaining
restriction on the dimension coordinate.

It suffices to check the two inclusions of Lemma~\ref{lem:half}
are equalities. Fix a Young corner $(i,j)$. The covolume of
\eqref{eq:glueS5} relative to the direct sum of the dimension and
sign lattices is $2^{b_i b_j}$. In a sequence of coordinate
projections the product of the section covolumes equals the total
covolume, by a block triangular basis. Use the ordinary dominance
sections as reference lattices on the identity blocks. Their product
has relative covolume one, regardless of their order as reference
coordinates. The proposed $221$ and $311$ lattices change that
product by
\begin{equation}\label{eq:vol}
   2^{r_ir_j}\,2^{-n_i n_j+b_i n_j+n_i b_j}
     =2^{b_i b_j},
\end{equation}
using~\eqref{eq:indices}. All other factors have been accounted
for exactly. Both inclusions therefore have index one.
For corners involving $P$, Lemma~\ref{lem:upper} already gives
the same $221$ tensor prescription, and $P$ contributes no other
remaining coordinate. The sections in the full algebra are now
tensors on the direct sums of the indicated lattices.
Lemma~\ref{lem:tensor} finishes the proof.
\end{proof}

\begin{example}[Why the sign occurs between the last two shapes]
For $(T,T)$ the exponents in~\eqref{eq:vol} are $4$ and
$-9+3+3=-3$. Their sum is one, the single parity constraint
of~\eqref{eq:glueS5}. For $(U,T)$ the two exponents are $2$ and
$-3+1=-2$, with sum zero. This accounts for the change in the
tensor lattices at the two shapes meeting the ordered-pair orbit.
\end{example}

\section{The finite cellular filtration}\label{sec:assembly}

\begin{proposition}\label{prop:smallH}
In types $H_3,H_4$ all the cell rings of Section~\ref{sub:H}
with diagonal rank at most two admit cell data over $\mathcal R$.
\end{proposition}
\begin{proof}
If the common character is simple, every corner has rank one.
For a basis vector $u$ in the $(i,j)$ corner one has $uu^*=e_i$
and $u^*u=e_j$ by the trace pairing. In the other cases left
multiplication by $x$ from the $i$th diagonal corner on the
$(i,j)$ corner gives a nonnegative integral symmetric matrix $N$
of size two with $N^2=1+\epsilon N$. Its eigenvalues are the two
different roots, since each constituent occurs once in both columns.
For $\epsilon=0$ the trace is zero, and for $\epsilon=1$ it is one.
Thus there is a basis vector $u$ with
$\langle xu,u\rangle=0$. Its product $uu^*$ has coefficients
$1,0$ in the diagonal basis, by orthonormality. Hence $uu^*=e_i$.
Now $u^*u$ is a self-adjoint idempotent with trace one, and
$\langle e_j-u^*u,e_j-u^*u\rangle=0$. Thus $u^*u=e_j$.

Fixing one column $j$ and choosing such $u_i$ in each corner
gives matrix coordinates $a\mapsto u_i a u_k^*$ between columns
$i,k$ over the $j$th diagonal ring. The inverse is multiplication
by $u_i^*$ and $u_k$. The quadratic polynomial of $x$ factors over
$\mathcal R$ as $(x-\xi_1)(x-\xi_2)$. Use $x-\xi_1,1$ in the
diagonal ring and the corresponding matrix units. Both roots lie
in $\mathcal R$ and neither their sum nor their difference needs to
be inverted.
\end{proof}

\subsection{The large cell of \texorpdfstring{$H_4$}{H4}}\label{sub:largeH}

We give the integral argument for the remaining cell. There are
two distinct questions. A cyclic description of the mixed corners
will reduce all the lattice pairings to three diagonal multiplication
tables. A rank-one projection in a matrix block will then turn the
discriminants of those pairings into tensor factorizations.

\begin{lemma}[Three representatives]\label{lem:threeH}
All columns of a given type $A,B,C$ can be identified by
multiplications by partial isometries, meaning elements $u$ with
$uu^*=e_i$ and $u^*u=e_j$. In the corners $BA,CA,CB$ a single
element $x$ generates each corner over its left diagonal ring.
More explicitly the following table gives $x=t_w$ and its two
products.
\[
\begin{array}{ccll}
\toprule
 &w&xx^*&x^*x\\
\midrule
 BA&acdcbadcba&b_1+b_2+b_3&a_1+a_2+a_3\\
 CA&cdcbadcbadcba&c_2+c_3+c_5&a_1+a_3+a_5\\
 CB&cdcbdcbadcd&c_1+c_2+c_3&b_1+b_2+b_4\\
\bottomrule
\end{array}
\]
\end{lemma}
\begin{proof}
Here are details of the short multiplications in this table.
In a product $T_wT_{w^{-1}}$ write $u=v-v^{-1}$, using weight
one. Starting at $w$, read its letters from the right. At $y$ with
letter $s$ go to $ys$ and, if $ys<y$, also allow staying at $y$
with factor $u$. If the highest power is six, the coefficient of
$u^6$ at each word in the large cell gives the coefficient of
its $t$-vector in $t_wt_{w^{-1}}$. Indeed changing the two inputs
from $T$ to $C$ adds only strictly negative multiples of products
whose outputs in this cell have degree at most six. The change
from $T$ to $C$ on the output leaves the degree-six terms unchanged.
This is the elementary case of \cite[\S2, (1)--(3)]{AlvisRing}.
The dagger convention gives the same structure constants.

For precision the next array lists the maximal choices, giving the
positions where one stays, numbered from the right, in the order
of the summands above. The second column uses the word as printed,
the third the literal reversal of that word. Write $A,B,C,D$ in a string of positions
for $10,11,12,13$.
\[
\begin{array}{ccc}
 BA &14789A,\ 12359A,\ 12356A&15689A,\ 12389A,\ 12347A\\
 CA &125ACD,\ 1256AD,\ 123569&589BCD,\ 1289AD,\ 12369D\\
 CB &1269AB,\ 1238AB,\ 12348B&1489AB,\ 1236AB,\ 12357B
\end{array}
\]
One obtains the entries by keeping a partial choice with $k$
stays only if $k$ plus the number of unread letters is at least six.
For instance $14789A$ leaves $acdcdc$, the unit word for $B$.
Nonzero output at these units places the inputs in the indicated
corners by Proposition~\ref{prop:P}. For $w=abadcba$ and
its reversal the sole maximal choice is $123567$, with respective
outputs $abadcbad$ and $abacba$.
The latter is the unit word for $A$. Thus $t_w^*t_w=a_1$ and
$t_wt_w^*$ is the column unit at $abadcbad$. Indeed the input is
now in the large cell, and the single output on the left has
trace one.

We explain how the three columns suffice. Denote the right string
reversals for $ab,bc,cd$ by $P,Q,R$, applied in reading order.
By Lemma~\ref{lem:inter} the intertwining permutations in
Section~\ref{sub:H} are partial isometries. The following are
representatives of the resulting columns. The last column lists
their right descent sets, suppressing braces. A dash denotes the
empty sequence.
\begingroup\small
\[
\begin{array}{cll}
\toprule
 \text{starting word}&\text{sequences}&\text{right descents}\\
\midrule
 abacba&-,R,RP,RPQ&abc,ad,bd,c\\
 abacbad&-,Q,QP,QPR&abd,ac,bc,d\\
 acdcdc&-,P,PR,PRQ,PRQP&acd,bd,c,bd,ad\\
 &PRQR,PRQPR,PRQPRQ,PRQPRQR,PRQPRQRP&bc,ac,abd,ac,b\\
 cbdcbdcbdcbdcd&-,Q,QP,QR,QPR,QPRQ&cd,bd,ad,bc,ac,ab\\
\bottomrule
\end{array}
\]
\endgroup
The two occurrences of $bd$ in the third row are distinguished
by a further $P$, which gives $acd$ and $ad$. For the two $ac$'s
the same test gives $bc$ and $b$. The first two rows are linked
by the preceding partial isometry. In particular the second
starting word is $abacbad=abcdaba=(abadcba)^{-1}$ by commuting letters.
The counts exhaust the columns.

Finally, for $x$ in the displayed mixed corner set $N=xx^*$.
The Gram matrix of the vectors $u_sx$, with $u_s$ the left
diagonal basis, is the matrix of right multiplication by $N$,
since its entries are $\tau(u_s N u_t^*)$. The corner ranks are
$13,14,18$ by the column characters. Here are principal minors
of those orders from the diagonal tables.
\[
\begin{array}{clc}
 BA &1\text{--}9,\ 11,\ 13,\ 14,\ 15&1\\
 CA &1\text{--}10,\ 12,\ 13,\ 16,\ 18&1\\
 CB &1\text{--}14,\ 16,\ 18,\ 19,\ 21&1
\end{array}
\]
For example one may take the indicated rows and columns of the
sum of the three right multiplication matrices, using
$R_u= * L_{u^*} *$. The ambient corner has an orthonormal integral
basis. A full Gram determinant of one proves that the indicated
vectors already form a basis.
\end{proof}

\subsection{Discriminants and rank-one projections}\label{sub:pivot}
Work over $\mathcal R=\Z[\varpi]$ with field $F=\Q(\sqrt5)$.
This is a principal ideal domain. Rounding the two coefficients
in $1,\varpi$ leaves an error of absolute norm at most $3/4$,
by the formula $N(x+y\varpi)=x^2+xy-y^2$.
Use the three representative columns and a fixed order of simple
labels. In a step for $\la$ write $L$ for the section lattice of
Section~\ref{sec:equiv} over $\mathcal R$. Write $O$ for the image
of the whole order on this block. For each column $i$ present
put $V_i=e_iV_\la$, $r_i=\dim_F V_i$ and $L_{ij}=e_iLe_j$.
Use the ordinary trace on the block and put
\[
 D_{ij}=\left(\det\big(\tr(X_sX_t^*)\big)_{s,t}\right),
 \qquad (X_s)_s\text{ a basis of } L_{ij}.
\]
These are ideals, so a change of basis has no effect. We suppress
the label on $L,O,r_i,D_{ij}$ when discussing one step.

\begin{lemma}[A rank-one projection test]\label{lem:pivH}
Suppose, locally at a prime, that there are ideals $h_i$ with
\begin{equation}\label{eq:detH}
                      D_{ij}=h_i^{r_j}h_j^{r_i}.
\end{equation}
Then $L$ is a scalar multiple of a tensor square as in
Lemma~\ref{lem:tensor} in either of the following cases.
\begin{enumerate}
\item All $r_i$ present are one.
\item There is a self-adjoint rank-one idempotent $q\in O$
contained in one diagonal corner, with
$D_{iq}=h_i$ for every $i$. Here $D_{iq}$ uses $e_iLq$.
In particular one may use $q=e_j$ if $r_j=1$ and $h_j=(1)$.
\end{enumerate}
The test can also be applied in reverse order with
$h'_i=(f_\la^{r_i})/h_i$. If the tensor assertion holds at each
prime then it holds over $\mathcal R$.
\end{lemma}
\begin{proof}
Since $L$ is a two-sided ideal of $O$, the products
$(e_i Lq)(qLe_j)$ lie in $L_{ij}$. For bases $X_s$ of $e_iLq$,
$Y_t$ of $e_jLq$, the products $X_sY_t^*$ form a field basis.
Their trace Gram matrix is the Kronecker product of the two
one-column Gram matrices. This follows by cycling the trace
and using $\dim qV_\la=1$. In case (2) the determinant ideals
agree by~\eqref{eq:detH}, giving equality of lattices. Evaluating
all $X_s$ on a generator of $qV_\la$ identifies these products
with a tensor square divided by the squared length of that
generator. In case (1) use $q=e_j$ for one fixed $j$ and divide
the product lattices by a generator of $h_j$. The resulting
determinant ideals agree in every corner. In a one-dimensional
space over a discrete valuation field that determines the lattice
without any prior inclusion.

For reversal, the lattice for the reversed step is $f_\la L^\vee$,
where $\vee$ means dual under the ordinary trace pairing with $*$.
Indeed the original order is self-dual for $\tau(xy^*)$. A
functional on its saturated initial ideal which vanishes on the
preceding ideal extends to the order. Its representing element
vanishes on every preceding block, as is seen over $F$. Projection
onto $\la$ therefore gives exactly the reversed step, with the
factor $f_\la$ from the trace. This proves the formula for $h'_i$.
Trace duality preserves the tensor-square condition by taking
the dual lattice in both factors of~\eqref{eq:out}.

For descent, contract the second factor of $L$ by any fixed
nonzero field functional. The image $U$ is a full lattice, and
locally it is homothetic to the lattice in the tensor square.
Consequently $L=\mathfrak a(U\otimes U)$ with a fractional ideal
$\mathfrak a$. For example take the ideal generated by the
coordinates of $L$ in a tensor basis of $U\otimes U$ and compare
at every prime. This ideal is principal.
\end{proof}

\begin{proposition}\label{prop:H4}
For the large cell of $H_4$ the order of Table~\ref{tab:bigH}
gives a cellular basis over $\mathcal R$.
\end{proposition}
\begin{proof}
Write $p=\varpi$ and $\pi=2p-1=\sqrt5$ in this proof.
To specify the simple labels, use the following central elements
of the respective diagonal rings.
\[
 Z_A=a_4-a_{12},\qquad Z_B=b_3+b_4,\qquad Z_C=c_3+c_8 .
\]
Table~\ref{tab:bigH} gives their eigenvalues, with a dash for
an absent column. The entry $r$ lists the three ranks in order.
The last three entries generate the ideals of~\eqref{eq:detH}.

\begin{table}[htbp]
\centering\small
\caption{The order and discriminants for the cell of size $9144$.}\label{tab:bigH}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}crcrrrccc@{}}
\toprule
 & $r$ & $f$ & $Z_A$ & $Z_B$ & $Z_C$ & $h_A$ & $h_B$ & $h_C$\\
\midrule
1&100&10&$1$&--&--&$10$&--&--\\
2&110&10&$-1$&$0$&--&$5$&$10$&--\\
3&100&8&$2$&--&--&$8$&--&--\\
4&111&$600+960p$&$2+4p$&$3+4p$&$3+4p$&$12\pi$&$24\pi$&$120$\\
5&111&$150-90p$&$9-6p$&$4-3p$&$4-3p$&$6\pi$&$30$&$30$\\
6&222&12&$0$&$1$&$1$&$12$&$24$&$24$\\
7&112&$30+30p$&$-1-2p$&$p$&$p$&$5$&$5$&$150$\\
8&111&$60+90p$&$3+6p$&$1+3p$&$1+3p$&$2$&$2\pi$&$2\pi$\\
9&111&$1560-960p$&$6-4p$&$7-4p$&$7-4p$&$6$&$12$&$12\pi$\\
10&112&$60-30p$&$-3+2p$&$1-p$&$1-p$&$\pi$&$\pi$&$30$\\
11&122&40&$-2$&$3$&$3$&$1$&$20$&$4$\\
12&011&20&--&$1-2p$&$1-2p$&--&$\pi$&$\pi$\\
13&011&20&--&$-1+2p$&$-1+2p$&--&$1$&$1$\\
14&010&10&--&$-2$&--&--&$1$&--\\
15&001&$30+30p$&--&--&$-2-p$&--&--&$\pi$\\
16&001&$60-30p$&--&--&$-3+p$&--&--&$1$\\
\bottomrule
\end{tabular}
\end{table}

We detail the arithmetic giving the table. In diagonal corner $i$
let $Z$ be the matrix of multiplication by $Z_i$. Commuting it
with the generators in \cite[\S\S4--6]{AlvisRing} gives zero.
Writing $z_k$ for entry $k$ of that column, one obtains
\[
 \det(tI-Z)=\prod_{k:r_i(k)>0}(t-z_k)^{r_i(k)^2},
 \qquad
 E_k=\prod_{\ell\ne k}\frac{Z-z_\ell I}{z_k-z_\ell},
 \qquad
 (E_k)_{ee}=\frac{r_i(k)}{f_k}.
\]
Omit absent entries in the product, and use the unit index $e$.
The number of distinct roots is the number of constituents
in the corresponding column character. Thus each projection
selects one constituent. The entry at the unit gives its Schur
coefficient. To match columns, the repeated value $10$ is
resolved by $BA$ in Lemma~\ref{lem:threeH}. Its two products
act by $2$ at roots $-1,0$ in $A,B$, respectively, and by zero
at the other roots with $f=10$. For $f=30+30p,60-30p$, the
one-dimensional summands in $C$ are killed by both $CA$ and
$CB$ products $xx^*$. Since the mixed corners are cyclic, only
the two-dimensional summands in $C$ are shared.

We can resolve the last ambiguity by integrality. Take $x$ from
the $CB$ corner of Lemma~\ref{lem:threeH}. For the two roots
$-\pi,\pi$ of $Z_C$ at $f=20$, the scalars of $c_1,c_3$ are
$(p,-p)$ and $(1-p,p-1)$, respectively. These are entries of
$f E_k$ in the unit column, since $r_C=1$. In both cases
$xx^*=c_1+c_2+c_3$ acts by one. On every other shared summand
the scalars of $Z_B$ and $Z_C$ agree. If the two roots were
paired in opposite orders, we would have
\[
  \tau\big((xZ_B-Z_Cx)(c_1x)^*\big)
       =\frac{2\pi p-2\pi(1-p)}{20}=\frac12 .
\]
The left side is an integer by the based trace pairing.
Thus the matching is the one printed in the table.

Here are explicit determinant instructions for the last three
columns. They also give a way of deriving the entries without
choosing vectors in the simple modules. For a diagonal corner
take $Q=I$ with all indices. For $ij=BA,CA,CB$ take $Q$ to be
right multiplication by $N$ from Lemma~\ref{lem:threeH} and $I_0$
the list of indices of its displayed minor. Form the integral
matrices
\begin{equation}\label{eq:recurH}
       H_k=(f_k E_k^{\,t}Q)_{I_0,I_0}.
\end{equation}
Here $E_k$ is formed in the left diagonal ring. The expression
before multiplication by $f_k$ is the contribution of this
component to $\tau(xy^*)$, by the cyclic bases in the lemma.
Consequently $H_k$ gives the ordinary trace Gram matrix on the
full projected lattice. Integrality follows also by choosing a
stable lattice for the simple representation.

Start with $T=I$ of the corner rank and take the rows in decreasing
order. For each row put $m=r_i r_j$ and $G=T^tH_kT$.
Use the ideal generated by the minors of size $m$ of $G$ and
replace $T$ by $T$ times a basis of $\ker G$. Skip $m=0$.
The ideal so obtained is $D_{ij}$, since the new kernel is
exactly the kernel of projection onto that block. Indeed the
trace pairing is nondegenerate on the image over $F$. Splitting
off the saturated kernel gives a Gram matrix on a basis of the
image together with a zero block. In this order, the six lists
of nonempty ideals are given by
\[
 D_{ii}=(h_i^{2r_i}),\qquad
 D_{BA}=(h_B^{r_A}h_A^{r_B}),\quad
 D_{CA}=(h_C^{r_A}h_A^{r_C}),\quad
 D_{CB}=(h_C^{r_B}h_B^{r_C})
\]
with the generators printed in the table. Parentheses here
indicate the ideal of the stated product.

For an explicit reduction rule, only $2,3,\pi$ are needed.
The first two are inert, and $(5)=(\pi)^2$. No other prime
divides an $f_k$, so~\eqref{eq:conductor} handles all other
primes. At a prime select an entry $g_{ab}$ of least valuation.
Move column $b$ to the first available position and, for every
other remaining column $j$, subtract column $b$ times
$g_{aj}/g_{ab}$. Apply the same column operations to $T$.
Retire the pivot column of $G$. After $m$ pivots add the
valuations to obtain the exponent in $D_{ij}$ and keep only
the unretired columns of $T$. For example row 10 in the order
$AA,BA,BB,CA,CB,CC$ has exponents
\[
\begin{array}{c|rrrrrr}
 2&0&0&0&1&1&4\\
 3&0&0&0&1&1&4\\
 \pi&2&2&2&4&4&8
\end{array}
\]
and the unfiltered matrices $H_{10}$ themselves have ideals of maximal
nonzero minors prime to $\pi$ in all six corners.

For instance, in $AA$ the first two nonempty rows are 11 and 10.
In each case $H_k=v_k^{\,t}v_k$, since the matrix has rank one
and unit entry $(1,1)$. The first row $v_k$ is palindromic.
Its first seven entries, from~\eqref{eq:recurH}, are
\[
\begin{array}{c|rrrrrrr}
 11&1&2&3&1&0&-2&-1\\
 10&1&p-1&1-p&p-2&3-p&1-p&2p-2 .
\end{array}
\]
On the kernel of $v_{11}$ take the basis
$a_i-v_{11,i}a_1$ for $2\le i\le14$.
The coordinates of $v_{10}$ there are obtained by deleting
the first entry of $v_{10}-v_{11}$. All are divisible by
$\pi$ (reduce $p$ to $3$ modulo $\pi$), and the coordinate
indexed by $7$ is $\pi$ itself. Hence the filtered Gram
entries generate $(\pi^2)$, whereas the unfiltered entries
generate the unit ideal.

Apply Lemma~\ref{lem:pivH}. All except rows 6, 7, 10, 11
have rank one wherever present. For row 11 use the $A$ unit.
For row 7 use the $A$ unit at $2,3$, and use it in reverse at
$\pi$. For row 10 use the $A$ unit at $2,3$. At $\pi$ the
unfiltered assertion just made shows that $O$ is self-dual for
the ordinary trace. It lies in an endomorphism ring of a stable
lattice, which is also self-dual for $(X,Y)\mapsto\tr(XY)$.
As $O$ is stable under $*$ this gives equality. A two-sided
ideal in the full matrix order is a scalar multiple of it.
The adjoint form can be scaled to be unimodular, by the last
argument of Proposition~\ref{prop:good}. Hence $L$ has the
required form.

For row 6 work in reverse at both $2$ and $3$. In the $C$ corner
$c_1^2=c_1+c_2$ and the two eigenvalues on the selected plane
are $p,1-p$. Take $q$ to be the projection onto the $1-p$ line
at $2$ and the $p$ line at $3$. It belongs to $O$, since the
difference is a unit at these primes. It is self-adjoint.
The discriminants with this projection are
\[
\begin{array}{c|rrr|rrr}
 &\multicolumn{3}{c|}{\operatorname{ord}D'_{iq}}
 &\multicolumn{3}{c}{\operatorname{ord}h'_i}\\
 &A&B&C&A&B&C\\ \hline
 2&2&1&1&2&1&1\\
 3&1&1&1&1&1&1
\end{array}
\]
To obtain the first three columns, eliminate rows 1 through 5
of the label table in that order. In~\eqref{eq:recurH} for
$CA,CB,CC$ replace $E_6$ by $(L_{c_1}-\xi I)E_6$, with
$\xi=p$ at $2$ and $1-p$ at $3$. Here $L_{c_1}$ means ordinary
left multiplication in the diagonal ring. The omitted denominator
is a unit. Take two pivots. This gives $D'_{qi}=D'_{iq}$ by
transposition. The second half of the array uses $f_6=12$.
At the prime above $5$ this coefficient is a unit, so the
conductor formula~\eqref{eq:conductor} separates the sixth block.
Lemma~\ref{lem:pivH} now applies to every row.

Finally, restore all columns by the partial isometries in
Lemma~\ref{lem:threeH}. Multiplication by $u_i$ on the left
and $u_j^*$ on the right copies each representative corner,
preserving the supports on simple labels. On a tensor square
this just repeats the corresponding summands of its lattice.
Lemma~\ref{lem:tensor}, whose proof works over $\mathcal R$,
gives the claimed datum.
\end{proof}

\begin{example}
In row 11 the three dimensions of the multiplicity spaces are
$1,2,2$. The corresponding simple module has dimension
$8+20+12=40$. The mixed determinant ideals for $BA,CA,CB$ are
$(20),(4),(20^2\cdot4^2)$. The first two are the individual
column determinants at the $A$ projection. Their squares give
the third one after multiplication. This step uses the prime
$2$ in the form, even though the basis itself is integral.
\end{example}

\begin{theorem}[Finite construction]\label{th:finite}
Let $(W,S)$ be finite and take $\Zwa$ as in
Section~\ref{sub:trace}.
For each weight $X$ and each incident chamber choose an infinitesimal
weight in that chamber. Over $\Zwa[\Gamma]$ there is a constant
cell datum for $\HH_X$, supported on its two-sided cells, whose
chain inside each cell refines the two-sided filtration from the
chosen chamber. For every finite Weyl group this is a datum over
$\Z[\Gamma]$. All the resulting cellular chains specialize over
arbitrary commutative coefficient algebras.
\end{theorem}
\begin{proof}
It is enough by Theorem~\ref{th:move} to handle positive chamber
weights. We give the component arguments to specify the coefficient
rings.

In type $A$ all the cells have a single label with $f_\la=1$
\cite[\S22]{LusztigBook}. In the positive open type $B$ chambers
one can use \cite[Lemma~5.6]{ZS}. Equivalently, all the coefficients
are one and Proposition~\ref{prop:good} and
Theorem~\ref{th:criterion} apply. The signed construction prescribes
a particular choice on each chamber cell. For $D_n$ use
Theorem~\ref{th:D}, and for $F_4$ use Corollary~\ref{cor:four}.
For $E_6,E_7,E_8$ use Proposition~\ref{prop:small} and
Theorem~\ref{th:E8} with Table~\ref{tab:LO}, followed by
Theorem~\ref{th:criterion}. The dihedral factors are covered by
Propositions~\ref{prop:dihedral} and~\ref{prop:odd} together with
the four or two singleton sections. In $H_3,H_4$ use
Propositions~\ref{prop:smallH} and~\ref{prop:H4}.
In particular the three primes of
\cite[Example~4.9 and Theorem~5.5]{Glead} in type $H_4$ need
not be inverted for this cellular order.

Extend the component data to the common ring. Products of basis
elements give the tensor product datum, since the factors commute,
the involution acts factorwise and the cellular action is triangular
in the product order. The cells and their lower sets are computed
with the componentwise preorder. Choose any linear extension first
on cells and then on the labels inside each cell. Sign transport
and Theorem~\ref{th:move} finish the construction. The bases and
the defining action formulas persist under arbitrary scalar extension.
\end{proof}

\begin{corollary}[Specialization at bad primes]\label{cor:modular}
Fix the chamber and datum of Theorem~\ref{th:finite}. For every
homomorphism $\Zwa[\Gamma]\to k$ to a field, the nonzero quotients
of the specialized cell modules by the radicals of their cell
forms give the absolutely simple modules, each once. In the
composition multiplicity matrix, the rows with nonzero form
give a unitriangular square submatrix in a compatible order.
\end{corollary}
\begin{proof}
The basis and the two cellular identities persist over $k$.
Apply the specialization and simple-module results of
Graham and Lehrer recalled in Section~\ref{sub:datum}.
In particular the order inside a two-sided cell is retained.
\end{proof}

\begin{example}[A tie in the lowest $\ba$-value]\label{ex:modular}
In equal-parameter type $B_2$ take both weights to be one, put
$q=v^2$ and normalize the generators to $\widehat T_s=vT_s$,
with roots $q,-1$. Consider
\[
 A=\begin{pmatrix}-1&1\\0&q\end{pmatrix},\qquad
 B=\begin{pmatrix}q&0\\2q&-1\end{pmatrix}.
\]
They satisfy the quadratic relations and
$\tr(AB)=0$, $\det(AB)=q^2$, so $(AB)^2=(BA)^2=-q^2I$.
The two eigenlines of $A$ over $\Q(v)$ are spanned by
$(1,0)^{\rm tr}$ and $(1,q+1)^{\rm tr}$. Neither is stable under
$B$. This gives an absolutely simple module $V$ of dimension
two. Together with the four one-dimensional choices of roots it
accounts for all eight dimensions of the split algebra.

Localize $\Z[v^{\pm1}]$ at $(2)$ and reduce the indicated
lattice to $\F_2(v)$. The matrices become upper triangular.
Write $L$ and $L'$ for the reductions of the mixed characters
$(-1,q)$ and $(q,-1)$, respectively, listing the eigenvalues of
the two generators. Their composition multiplicities are
\[
 \begin{array}{c|cc|c}
  \text{ordinary module}& L&L'&\ba\\ \hline
  (-1,q)&1&0&1\\
  V     &1&1&1\\
  (q,-1)&0&1&1
 \end{array}
\]
by the diagonal entries and \cite[Example~4.3]{Gcell}.
The two omitted one-dimensional modules remain distinct from
both columns. Thus each of these columns has two rows of least
$\ba$-value. The order supplied by Corollary~\ref{cor:modular}
can distinguish rows with the same value. Compare
\cite[Theorem~2.1]{Jacon} and \cite[Example~4.4]{Gcell}.
\end{example}

\begin{example}[Intersecting walls]\label{ex:product}
Take $B_2\times I_2(6)$ with equal positive weights on each
factor. The two equalities are independent walls. The product
of the two middle cells has size $6\cdot10=60$.
The ranks of the two-sided chamber sections inside the two
middle cells are $1,4,1$ and $1,8,1$, respectively, by
Section~\ref{sub:dihedralinput}. On the second side
Proposition~\ref{prop:dihedral} and Example~\ref{ex:g2} further
refine the rank-eight step by two cellular sections of rank four.
Thus the ranks of the two-sided chamber sections and of their
cellular refinement are, respectively,
\[
 \begin{pmatrix}
   1&8&1\\4&32&4\\1&8&1
 \end{pmatrix}
 \qquad\text{and}\qquad
 \begin{pmatrix}
   1&4&4&1\\4&16&16&4\\1&4&4&1
 \end{pmatrix}.
\]
Each array sums to $60$. Corollary~\ref{cor:tower} identifies the
maps on the specified two-sided sections in the first array
along the two paths to the intersection. For the second array
one also chooses an order of the two roots in Example~\ref{ex:g2}.
\end{example}

\begin{example}[A limitation of the original basis]\label{ex:raw}
For $B_2$ at equal positive weights, the two-sided cell sizes
are $1,6,1$. Its middle has three labels of dimensions $1,2,1$.
No single tensor square has rank six. In fact even signs on the
original basis cannot supply a cell datum for this algebra with
the given involution, by \cite[Example~5.8]{ZS}. The reason is
that the triangular axiom forces every two-sided cell of that
basis into a single label, whereas the largest available label
has square rank four. The new vectors in~\eqref{eq:move} avoid
this obstruction.
\end{example}

\section{The integral cost of separating labels}\label{sec:defect}

Keep $W$ a finite Weyl group. A filtration by integral cell
modules need not split. We measure the discrepancy between the
given lattice and the sum of the lattices obtained by isolating
one generic label at a time.

\subsection{Central projections}
Let $M_0$ be $J_\cc$ or a column $J_\cc e_D$, where $D$ is a
left cell in $\cc$. Write $p_\la$ for multiplication by the
primitive central idempotent of $\Q J$ at $\la$. Define
\[
 M_0(\la)=M_0\cap p_\la(\Q M_0),\qquad
 \mathcal D(M_0)=M_0\big/\bigoplus_\la M_0(\la).
\]
This quotient is finite. Its exponent is the least positive integer
annihilating it, with exponent one for the zero group. In Hecke
coordinates put $A_\Z=\Z[\Gamma]$. By~\eqref{eq:ext} and
Lemma~\ref{lem:generic}, the corresponding quotient of the Hecke
lattice by the sum of its intersections with the generic isotypic
spaces is $A_\Z\otimes\mathcal D(M_0)$. Indeed the projections
are rational constant matrices and the intersection with their
images can be taken coefficient by coefficient.

\begin{proposition}\label{prop:exponent}
The exponent of $\mathcal D(M_0)$ divides the least common multiple
of the $f_\la$ for its constituents. Equality holds for a column
if all its constituents occur once. It holds for a two-sided lattice
if each of its constituents occurs with multiplicity one in at
least one column, which may depend on the constituent.
\end{proposition}
\begin{proof}
An integer $m>0$ kills the quotient exactly when $mp_\la$ maps
$M_0$ into $M_0$ for every $\la$. By~\eqref{eq:conductor},
$f_\la p_\la\in J$ as a central element, proving the upper bound.
If $\la$ occurs once in column $D$, then
\[
                 \tau(p_\la e_D)=1/f_\la .
\]
Integrality of $mp_\la e_D$ forces $f_\la\mid m$, for either
lattice containing this column. This proves the assertion.
\end{proof}

\begin{proposition}[The finite group in an equivariant cell]\label{prop:lcmK}
For a cell ring $K_G(\Omega\times\Omega)$ as in
Table~\ref{tab:LO}, the separation exponent of the entire ring
and of every column is $|G|$. In the exceptional matrix rings
over $\Z[C_2]$ it is two.
\end{proposition}
\begin{proof}
The based trace is the sum over point orbits of the multiplicity
of the trivial representation on a diagonal fibre. Averaging over
the point stabilizers and then exchanging the two sums gives
\[
 \tau(D)=\frac{1}{|G|}\sum_{g\in G}\tr D(g)
        =\sum_{[g]}\frac{\tr D(g)}{|C_G(g)|}.
\]
On the multiplicity space for an irreducible $\nu$ of $C_G(g)$
the resulting coefficient is $\dim\nu/|C_G(g)|$. Each reciprocal
is an integer by Proposition~\ref{prop:good} and divides $|G|$.
At $g=1$ the trivial constituent occurs once for each transitive
orbit in $\Omega$. Thus each column sees a multiplicity-one
label with coefficient $f=|G|$. Apply the two bounds in the proof
of Proposition~\ref{prop:exponent}. For a matrix ring over
$\Z[C_2]$ use the identity coefficient on the group ring.
\end{proof}

\begin{example}
The family in Example~\ref{ex:E6} has exponent six and the
family in Theorem~\ref{th:E8} has exponent $120$ in every
column. In the five-label $F_4$ cell the three column types
$U,V,W'$ have exponents $2,6,6$, respectively. These values
come from the integral projections and do not require a choice
of cellular order.
\end{example}

\begin{corollary}\label{cor:boundB}
In type $B_n$ at $b=ra$, $a>0$, $r\ge1$ integral, a column with
$2d+r$ singles has separation exponent $2^d$. The same formula
holds for its symbol-family summand in the two-sided lattice.
The largest exponent among these columns at rank $n$ is
\begin{equation}\label{eq:max}
       2^{\left\lfloor(\sqrt{r^2+4n}-r)/2\right\rfloor}.
\end{equation}
In type $D_n$ with $2d+2$ singles the exponent is $2^d$.
\end{corollary}
\begin{proof}
Use Proposition~\ref{prop:exponent} and the symbol data of
Section~\ref{sub:symbols}. Columns supported in disjoint families
have zero mutual corners and give integral summands.

For the maximum let the two row lengths be $N+r,N$. With $2d+r$
singles there are $N-d$ doubles. The least total sum of the entries
is achieved by putting the doubles first, at $0,\ldots,N-d-1$,
and then taking consecutive singles. Subtracting the offsets
$\binom{N+r}2+\binom N2$ gives the minimum rank $d(d+r)$.
Equivalently, delete the initial doubles and take rows of lengths
$d+r,d$ on the singles $0,\ldots,2d+r-1$. Increasing the last
single achieves every larger rank. Adjacent pairs and $r$ free
vertices give an admissible matching, so the bound occurs in a
column. Solving $d(d+r)\le n$ proves~\eqref{eq:max}.
\end{proof}

For a two-sided lattice the statement concerns the sum of the
individual generic blocks inside that section. It does not assign
an order to any particular extension class. At a positive integral
wall the localization inverting two agrees with the splitting
in \cite[Theorem~3.4]{ZCrit}. Formula~\eqref{eq:max} specifies how
large the integral denominators can be as the rank varies.

\begin{example}\label{ex:exp}
For $r=1$ the first ranks with exponents $2,4,8,16$ are
$2,6,12,20$. At $r=2$ they are $3,8,15,24$. Thus inverting one
prime suffices at all these walls, although no fixed power of two
annihilates all the integral quotients.
\end{example}

\begin{corollary}[Cell counts on a type $B$ wall]\label{cor:Bdrop}
Let $1\le j<n$, $a>0$ and $b=ja$. For a bipartition $\lambda$
of $n$ write $d_\lambda$ for its degree and $2m_\lambda+j$ for
the number of singles in its symbol. The numbers $N_L,N_R,N_{LR}$
of left, right and two-sided cells are
\begin{equation}\label{eq:counts}
 N_L=N_R=\sum_{\lambda}\frac{d_\lambda}{2^{m_\lambda}},
 \qquad
 N_{LR}=\sum_{\lambda}
        \binom{2m_\lambda+j}{m_\lambda}^{-1}.
\end{equation}
Each number is strictly smaller than in either incident open
chamber.
\end{corollary}
\begin{proof}
We spell out the count from the classical symbol rules in
Section~\ref{sub:symbols} and the incidence of
\cite[Theorem~4.9]{ZS}. Sum $\tau(e_D)=\tau(e_De_D^*)=1$
over the left cells $D$. Since $\sum_D e_D=1_J$,
\eqref{eq:schur} gives $N_L=\sum_\lambda d_\lambda/f_\lambda$.
Now $f_\lambda=2^{m_\lambda}$. Inversion gives $N_R=N_L$.

For the second formula, if $x\in D$ and $x^{-1}\in D'$ then
$e_{D'}t_xe_D=t_x\ne0$. Thus $D,D'$ share a label by
Lemma~\ref{lem:generic}, and their labels belong to the same
symbol family. A path in the two-sided preorder with endpoints
in one two-sided cell stays in that cell. Each of its steps
is a left or right equivalence by Proposition~\ref{prop:P}(1).
It follows by inversion at a right step that the family is
constant on the cell.

For the converse, write a word on the ordered singles, using
one letter for each row. Interchanging adjacent distinct letters
keeps both words in the support of one column. Pair those two
vertices first, remove them and repeat on adjacent unlike
letters in the remaining word until only the $j$ excess letters
remain. Reversing these deletions gives a noncrossing matching
with no pair enclosing a free vertex. The character rule supplies
the required column. Since adjacent interchanges connect all
choices of the $m_\lambda$ singles for the shorter row, and a
simple label occurs in only one two-sided cell ring, the entire
family belongs to that cell. Its size in simple labels is
$\binom{2m_\lambda+j}{m_\lambda}$, proving~\eqref{eq:counts}.

In an open chamber all $f_\lambda=1$. Each column is simple by
\eqref{eq:schur} and $\tau(e_D)=1$. The common-label argument
then gives a single label per two-sided cell. Thus the chamber
counts are $\sum_\lambda d_\lambda$ and the number of
bipartitions, respectively. On the wall the construction of
Corollary~\ref{cor:boundB} with $d=1$ starts at rank $j+1$.
Increasing the last single gives a label with $m_\lambda=1$
in every rank $n\ge j+1$. This makes both decreases strict.
\end{proof}
\begin{example}[The two walls of $B_3$]\label{ex:Bthree}
In an open chamber the ten bipartitions of three give ten
two-sided cells and twenty columns. The degrees for the four
possible sizes of the second partition are
$(1,2,1)$, $(3,3)$, $(3,3)$ and $(1,2,1)$.
For a mixed bipartition the three choices of the position of
the singleton give the degree three in the standard bitableau
basis \cite{DJMathas}.

On either wall $d\le1$. Delete initial doubles by reversing
the shift of Section~\ref{sub:symbols}. For $j=1$ the two
multisets with $d=1$ are $\{0,1,3\}$ and
$\{0,1,1,2,3\}$. For $j=2$ there is just $\{0,1,2,3\}$.
Indeed the latter is minimal, while the first two come from
one extra unit in the minimum-sum construction, either by
raising the last single or by moving the last double past the
first single before undoing the initial shift. For each multiset the short row chooses one
single. Adjacent choices occur together in a column by the
matching rule, so the corresponding labels form one two-sided
cell. Distinct multisets cannot be joined, by the common-label
argument in the proof of Corollary~\ref{cor:Bdrop}.

In increasing order of the chosen single, the degree lists are
$(2,3,1)$ and $(1,3,2)$ at $j=1$, and $(1,3,3,1)$ at $j=2$.
Each column in such a family has length two. The number of
columns it contributes is therefore half the sum of these
degrees. The remaining labels contribute their degrees unchanged.
This gives the following counts.
\[
 \begin{array}{c|ccc}
   (a,b)& \text{left}& \text{right}& \text{two-sided}\\ \hline
   (2,1),\ (2,3),\ (2,5)&20&20&10\\
   (2,2)&14&14&6\\
   (2,4)&16&16&7
 \end{array}
\]
\end{example}

\subsection{Two axes in type \texorpdfstring{$B$}{B}}
\begin{proposition}\label{prop:axes}
For $a>0,b=0$ the exponent in a column with $2m$ singles is $2^m$.
For $a=0,b>0$ the cells are indexed by a number $k$, $0\le k\le n$,
and both the two-sided exponent and each column exponent in cell $k$
are $k!(n-k)!$. At the origin the exponent is $|W|$ for every
finite Weyl group.
\end{proposition}
\begin{proof}
For $b=0$ use the column description of Section~\ref{sec:match}
and Proposition~\ref{prop:exponent} with Lemma~\ref{lem:Df}.

For $a=0$ the positive reflection subgroup is $A_1^n$ and the
zero-weight group is $S_n$, permuting the factors
\cite[\S2]{BonSemi}. Its leading algebra is the crossed product
of the ring of functions on subsets of $\{1,\dots,n\}$ with $S_n$.
The orbits have fixed cardinality $k$. Choose permutations $g_I$
taking the reference $k$-subset to $I$. For $gJ=I$ the element
$\delta_I[g]$ goes to $E_{IJ}\otimes g_I^{-1}gg_J$, giving
\[
            J_k\simeq
       \Mat_{\binom nk}\bigl(\Z[S_k\times S_{n-k}]\bigr).
\]
The trace is the matrix trace followed by the identity coefficient.
For $H=S_k\times S_{n-k}$ its Schur coefficients are
$|H|/\dim V$ and the trivial representation has multiplicity
one in a column. Hence every exponent is at most $|H|$ and the
trivial projection requires $|H|$. At the origin apply the same
argument to $\Z[W]$.
\end{proof}

\subsection{Elementary divisors for the matching cells}
Return to all the matching families in Section~\ref{sec:match},
including $b=0$ and every positive integral ratio in type $B$.
The $(i,j)$ corner is a direct summand even over $\Z$.
Write $\mathcal D_{ij}$ for its quotient by the sum of its
individual intersections with the simple blocks.

\begin{theorem}\label{th:smith}
In a nonzero corner let $l$ be the number of cycles in the
superposition, using the reduced matching for $D$. Then
\begin{equation}\label{eq:smith}
       \mathcal D_{ij}\simeq
         \bigoplus_{k=1}^{l}
            (\Z/2^k\Z)^{\binom lk}.
\end{equation}
For the whole column take the direct sum over $i$, and for the
two-sided section take the direct sum over $i,j$.
\end{theorem}
\begin{proof}
The scale and the signs in~\eqref{eq:walsh} cancel from the quotient.
For the sign matrix $H_l$ of $\mathcal W_l$ one has
$H_l^{-1}=2^{-l}H_l^{\rm tr}$. Thus the intersection with each
coordinate axis is generated by $2^l$ times its unit vector.
The quotient is $\mathcal W_l/2^l\Z^{2^l}$. Now $H_1$ has Smith
entries $1,2$. Tensoring the two unimodular operations in a Smith
reduction gives the entries $2^k$ with multiplicity $\binom lk$
for $H_l$. Taking the indicated quotient reverses the exponents
from $k$ to $l-k$, giving~\eqref{eq:smith}. The corner cuts commute
with every central projection, so their quotients add directly.
\end{proof}

\roomfor{8}
\begin{corollary}[Index of the separated lattice]\label{cor:axisindex}
Let $L$ be the nonzero corner of Theorem~\ref{th:smith} and
$L_{\rm ax}$ the sum of its intersections with the individual
block axes. For $l\ge1$ the exponent and the index are
\[
  \exp(L/L_{\rm ax})=2^l,\qquad
  [L:L_{\rm ax}]=2^{\,l2^{l-1}}.
\]
Both numbers are one for $l=0$.
\end{corollary}
\begin{proof}
In~\eqref{eq:smith} the largest elementary divisor is $2^l$ for
$l\ge1$. The base-two logarithm of the order of the group is
$\sum_{k=1}^l k\binom lk=l2^{l-1}$, by counting subsets with
one marked element. For $l=0$ the sum in~\eqref{eq:smith} is empty.
\end{proof}

\begin{example}\label{ex:smith}
In the middle of $B_2$ there are two columns. The two diagonal
corners have $l=1$ and the two mixed corners have $l=0$.
The column quotient is $\Z/2\Z$ and the two-sided quotient is
$(\Z/2\Z)^2$. In Example~\ref{ex:arcs} the mixed corner has
quotient $\Z/2\Z$, while either diagonal gives
$(\Z/2\Z)^2\oplus\Z/4\Z$. Thus in the latter corner the first
integer clearing all projections is four, whereas the index of
the separated lattice is sixteen.
\end{example}

\begin{corollary}\label{cor:twoflags}
For a type $B$ wall family as in Section~\ref{sub:flagsB}, over
a localization of $\Z$, a single basis of the two-sided lattice
or a column is adapted to both opposite flags if and only if
$d=0$ or $2$ is a unit.
\end{corollary}
\begin{proof}
A common basis of two opposite flags would span their
corresponding intersections by disjoint subsets of the basis.
After rational extension these are precisely the individual
simple blocks, or their column summands. Their ranks exhaust the
lattice. Hence the individual intersections must sum to the
whole lattice. By Theorem~\ref{th:smith} a diagonal corner has
$l=d$, so for $d>0$ the sum has nonzero quotient unless two is
inverted. Conversely when the quotient vanishes simply take
bases in the individual summands.
\end{proof}

\subsection{When one basis serves every constant ideal}

The obstruction has a formulation for all finite Coxeter groups.
It concerns even bases with no specified multiplication rule.

\begin{theorem}\label{cor:optimal}
Let $W$ be finite and $R$ a domain containing $\Zwa$. At any
weight the numbers $f_\la$ lie in $\Zwa$. The following
conditions are equivalent.
\begin{enumerate}
\item Every $f_\la$ is a unit of $R$.
\item There is a constant cellular basis supported on the cells
and adapted to every saturated constant two-sided ideal.
\item There is an $R$-basis of $M_R$ adapted to every saturated
constant two-sided ideal.
\end{enumerate}
When these conditions hold, the description of all constant
two-sided ideals in~\eqref{eq:arrow} applies.
\end{theorem}
\begin{proof}
By Theorems~\ref{th:finite} and~\ref{th:criterion}, the order
$\Zwa\otimes J_\cc$ has a cellular basis. Its cell modules are
free and give the simple representations after extension to $F$.
In particular $\chi_\la(t_w)$, the trace on such a module, belongs
to $\Zwa$. Over $F$ the ordinary central idempotent $p_\la$ satisfies
\[
              f_\la p_\la=\sum_{w\in\cc}
                                  \chi_\la(t_w^*)t_w
                \qquad(\la\text{ in }\cc),
\]
by~\eqref{eq:schur} and the dual bases for $\tau$.
Acting on the same cell module shows $f_\la\in\Zwa$.
Under (1) all the idempotents therefore belong to the order over
$R$.

We record why integral idempotents suffice over this general
domain. Put $J_R=R\otimes J_\cc$ and $K=\Frac(R)$.
If all $p_\la$ are integral, $J_R$ is the direct product of its
intersections with the simple blocks over $K$. Take any cellular
chain just constructed for $J_R$. Its steps are saturated and
each adds one generic block. Hence projection identifies each
section with the corresponding integral block, preserving
multiplication and involution. In the projected cellular basis
the product has the form $XBY$ of~\eqref{eq:GL}, where $B$ is
the symmetric Gram matrix. The block has a unit, so $B$ is
invertible. Sending $X$ to $XB$ gives the matrix realization
with adjoint involution required by~\eqref{eq:split}.
Theorem~\ref{th:all} now gives (2), and (2) implies (3).

Assume (3). Adjoin the coordinates strictly below $\cc$ to the
intersection with each individual block of $K\otimes_R J_R$.
These are saturated constant ideals by Corollary~\ref{cor:glue}.
The weak and strict lower ideals of $\cc$ are coordinate submodules
as well. On taking their quotient we obtain a basis of $J_R$
adapted to all the block intersections. These involve disjoint
subsets of the basis and their ranks exhaust it. Thus their direct
sum is $J_R$. Decomposing its unit makes the idempotents integral.
By the preceding argument each block is a full matrix order.
On such an order the dual for $\tau$ is the order multiplied by
$f_\la$, as in~\eqref{eq:conductor}. The order is self-dual, so
each $f_\la$ is a unit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
For (1), the coordinate projections of Theorem~\ref{th:proj}
give the transfer of Theorem~\ref{th:transfer}.
Apply Corollary~\ref{cor:finiteb} to compare with any weight of
the chosen chamber after augmentation. The cellular refinement
and its base changes are Theorem~\ref{th:finite}.
Part (2) is Theorem~\ref{cor:optimal}.
For (3) use Theorem~\ref{th:smith} for the corners and
Corollary~\ref{cor:boundB} for the columns. The pairing and the
comparison of forms are Theorem~\ref{th:opp} and
Corollary~\ref{cor:det}.
\end{proof}

\end{document}